\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array,longtable,graphicx,xcolor}
\usepackage{tikz,pgfplots}
\usetikzlibrary{arrows.meta,positioning,calc}
\pgfplotsset{compat=1.18}
\usepackage{listings}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\makeatletter\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{2ex \@plus .7ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}\makeatother
\newtheorem{theorem}{Theorem}

\newcommand{\nAAlphabetClasses}{69}
\newcommand{\nAAlphabetMargin}{19.6}
\newcommand{\nAAnchorValue}{16}
\newcommand{\nAAnchors}{10}
\newcommand{\nAAnswerExp}{49}
\newcommand{\nAAnswerTokens}{71}
\newcommand{\nAAnswerUmax}{63}
\newcommand{\nABarLayers}{10}
\newcommand{\nABarNew}{15}
\newcommand{\nABarRandom}{1,000}
\newcommand{\nABarReq}{30}
\newcommand{\nABarW}{16}
\newcommand{\nABarWlow}{15}
\newcommand{\nABlockPass}{259}
\newcommand{\nABuiltAdded}{66}
\newcommand{\nABuiltMachines}{3}
\newcommand{\nABuiltSha}{1f5806aa}
\newcommand{\nABuiltTensors}{465}
\newcommand{\nACAHundredDefN}{1,122,287,616}
\newcommand{\nACAHundredDefWrong}{56,616,763}
\newcommand{\nACAHundredN}{4,113,759,996,199}
\newcommand{\nACBoundC}{$1.07\cdot10^{-4}$}
\newcommand{\nACBoundN}{776,504,657,408}
\newcommand{\nACDefaultN}{888,477,696}
\newcommand{\nACDefaultShape}{$9{,}728\times2{,}560$}
\newcommand{\nACDefaultWrong}{55,802,630}
\newcommand{\nACExactN}{2,952,637,394,432}
\newcommand{\nACNormN}{834,951,803}
\newcommand{\nACPositions}{40,960}
\newcommand{\nACRecheckCpuN}{1,473,906,671,744}
\newcommand{\nACRecheckGpuN}{1,400,435,630,208}
\newcommand{\nACShapes}{6}
\newcommand{\nACShortN}{189,584,702,652}
\newcommand{\nACTwoFilesAll}{1,189}
\newcommand{\nACTwoFilesSame}{1,187}
\newcommand{\nACZeroN}{191,649,403,520}
\newcommand{\nAChangesNarrow}{11}
\newcommand{\nAChangesNeutral}{7}
\newcommand{\nAChangesWiden}{2}
\newcommand{\nAClauseAllEq}{1,488}
\newcommand{\nAClauseKept}{5,952}
\newcommand{\nAClauseMatrices}{8}
\newcommand{\nAClausePairs}{9,324}
\newcommand{\nACodeBudget}{19}
\newcommand{\nACodeExp}{14}
\newcommand{\nACodeExpNorm}{10}
\newcommand{\nAColumnsLeft}{331}
\newcommand{\nAColumnsZero}{2,212}
\newcommand{\nACompileMed}{2.3}
\newcommand{\nACompileSecondsMax}{27}
\newcommand{\nACompiled}{51}
\newcommand{\nADDCases}{210,066}
\newcommand{\nADDForeign}{2,545}
\newcommand{\nAEZFixedOld}{40}
\newcommand{\nAEZMax}{90}
\newcommand{\nAEZMin}{10}
\newcommand{\nAEZOld}{100}
\newcommand{\nAEnoughOne}{6}
\newcommand{\nAEnoughTwo}{14}
\newcommand{\nAEvalThreeA}{10}
\newcommand{\nAEvalThreeB}{32}
\newcommand{\nAEvalTwoA}{10}
\newcommand{\nAEvalTwoN}{99}
\newcommand{\nAFalseMergeOf}{50,000}
\newcommand{\nAFalseMergeStates}{53}
\newcommand{\nAFalseMergeTwoDigits}{16}
\newcommand{\nAFalseMergeTwoOf}{20,000}
\newcommand{\nAFalseMergeTwoPlaces}{18}
\newcommand{\nAFalseMergeTwoWrong}{19,155}
\newcommand{\nAFalseMergeWrong}{205}
\newcommand{\nAFeatName}{64}
\newcommand{\nAFeatOperand}{32}
\newcommand{\nAFileExhaustive}{55}
\newcommand{\nAFileExhaustiveOperands}{114,482,724,791}
\newcommand{\nAFileSampled}{30}
\newcommand{\nAFinalSha}{138fbe9d3b79}
\newcommand{\nAFirstMark}{17}
\newcommand{\nAFourBCalls}{184,373}
\newcommand{\nAFourBLayers}{6}
\newcommand{\nAFourBPrograms}{25}
\newcommand{\nAFourBProgramsSmall}{23}
\newcommand{\nAGateBound}{128}
\newcommand{\nAGateColumns}{16}
\newcommand{\nAGateWeight}{255}
\newcommand{\nAHeadMargin}{423.5}
\newcommand{\nAHeadNeed}{200}
\newcommand{\nAHeadSize}{128}
\newcommand{\nAHeldCompiled}{13}
\newcommand{\nAHeldMaxLayers}{6}
\newcommand{\nAHeldMinLayers}{3}
\newcommand{\nAHeldSimInputs}{232,509}
\newcommand{\nAHeldTotal}{15}
\newcommand{\nAHostLayers}{36}
\newcommand{\nAHostWidth}{2,560}
\newcommand{\nAInCorrect}{Final}
\newcommand{\nAInInstall}{Final}
\newcommand{\nAInLater}{Final}
\newcommand{\nAInMain}{Final}
\newcommand{\nAInNoCall}{Final}
\newcommand{\nAInRemovalAny}{Final}
\newcommand{\nAInRemovalFixed}{Final}
\newcommand{\nAInRemovalLast}{Final}
\newcommand{\nAInSilence}{Final}
\newcommand{\nAInSilencePublic}{Final}
\newcommand{\nAInUncalled}{Final}
\newcommand{\nAInjectControlOf}{50,000}
\newcommand{\nAInjectControlWrong}{39}
\newcommand{\nAJoinHEleven}{484}
\newcommand{\nAJoinLimit}{256}
\newcommand{\nAJoinRThirtyFour}{912}
\newcommand{\nAKnightClasses}{3}
\newcommand{\nAKnightHi}{7}
\newcommand{\nAKnightJoint}{9}
\newcommand{\nAKnightLayers}{3}
\newcommand{\nAKnightLo}{$-$7}
\newcommand{\nAKnightOut}{2}
\newcommand{\nALibAllMillions}{15.4}
\newcommand{\nALibClaimedCalls}{3,186,374}
\newcommand{\nALibExhaustive}{57}
\newcommand{\nALibExhaustiveAnswered}{111,794,452,073}
\newcommand{\nALibExhaustiveBillions}{114.82}
\newcommand{\nALibExhaustiveMaxExp}{10}
\newcommand{\nALibExhaustiveOperands}{114,822,724,791}
\newcommand{\nALibExtraCalls}{7,830,000}
\newcommand{\nALibFalseMerges}{2}
\newcommand{\nALibFirstAllExp}{6}
\newcommand{\nALibInjectCalls}{4,350,000}
\newcommand{\nALibKinds}{143}
\newcommand{\nALibModules}{113}
\newcommand{\nALibModulesAll}{71}
\newcommand{\nALibModulesNone}{37}
\newcommand{\nALibModulesSome}{5}
\newcommand{\nALibPlaces}{14}
\newcommand{\nALibPrefixFull}{6}
\newcommand{\nALibPrefixPass}{87}
\newcommand{\nALibPrefixPlanted}{2}
\newcommand{\nALibRandom}{1,000}
\newcommand{\nALibSampled}{30}
\newcommand{\nALibStates}{42}
\newcommand{\nALibSums}{29}
\newcommand{\nALibSumsJoin}{13}
\newcommand{\nALibSumsTuples}{1}
\newcommand{\nALibSumsValues}{15}
\newcommand{\nALibValid}{87}
\newcommand{\nALineAnsCert}{207}
\newcommand{\nALineAssumptions}{227}
\newcommand{\nALineCalls}{146}
\newcommand{\nALineCorrect}{38}
\newcommand{\nALineInstall}{104}
\newcommand{\nALineLater}{79}
\newcommand{\nALineMain}{26}
\newcommand{\nALineMarkText}{150}
\newcommand{\nALineNoCall}{69}
\newcommand{\nALineReadOK}{190}
\newcommand{\nALineRemovalAny}{92}
\newcommand{\nALineRemovalFixed}{124}
\newcommand{\nALineRemovalLast}{114}
\newcommand{\nALineSilence}{60}
\newcommand{\nALineSilencePublic}{133}
\newcommand{\nALineStartsLate}{167}
\newcommand{\nALineUncalled}{51}
\newcommand{\nALineVetoBits}{215}
\newcommand{\nALinkFLines}{23,396}
\newcommand{\nALinkFSha}{e088ad83}
\newcommand{\nALinkLines}{127,925}
\newcommand{\nALinkOLines}{7,185}
\newcommand{\nALinkOSha}{fbfcb998}
\newcommand{\nALinkSLines}{23,108}
\newcommand{\nALinkSSha}{b962a154}
\newcommand{\nALinkSha}{ee3971b6}
\newcommand{\nAMaxCombos}{$10^{6}$}
\newcommand{\nAMaxLayers}{10}
\newcommand{\nAMaxStates}{16}
\newcommand{\nAMaxSums}{10}
\newcommand{\nANameClasses}{552}
\newcommand{\nANameMargin}{28.8}
\newcommand{\nANamesUsed}{200}
\newcommand{\nANewCompiled}{20}
\newcommand{\nANewTokens}{129}
\newcommand{\nANewTotal}{20}
\newcommand{\nANextClassMore}{2}
\newcommand{\nANextClassOf}{50}
\newcommand{\nANextModulus}{97}
\newcommand{\nANextPeriodMore}{1}
\newcommand{\nAOperandPlaces}{15}
\newcommand{\nAOrderDistinctOne}{45}
\newcommand{\nAOrderDistinctTwo}{87}
\newcommand{\nAOrderProgsOne}{50}
\newcommand{\nAOrderProgsTwo}{132}
\newcommand{\nAOrderRefusedOne}{25.9}
\newcommand{\nAOrderRefusedTwo}{0.7}
\newcommand{\nAOrders}{1,000}
\newcommand{\nAOrdersFurther}{1,000}
\newcommand{\nAOrdinaryRows}{151,935}
\newcommand{\nAOwnGate}{128}
\newcommand{\nAPcBigMin}{3.7}
\newcommand{\nAPcCoreS}{10,745}
\newcommand{\nAPcFileS}{13.5}
\newcommand{\nAPcMaxMin}{4.3}
\newcommand{\nAPcMaxS}{258}
\newcommand{\nAPcMedMin}{2.0}
\newcommand{\nAPcMedS}{120}
\newcommand{\nAPcOneN}{15}
\newcommand{\nAPcPeak}{36.5}
\newcommand{\nAPcSmallCoreS}{1,902}
\newcommand{\nAPcSmallFileS}{4.5}
\newcommand{\nAPcSmallMaxS}{164}
\newcommand{\nAPcSmallMedS}{68}
\newcommand{\nAPcSumMaxMin}{14}
\newcommand{\nAPcSumMaxS}{832}
\newcommand{\nAPcSumMinS}{755}
\newcommand{\nAPcSumPeakMax}{66.4}
\newcommand{\nAPcSumPeakMin}{54.2}
\newcommand{\nAPeriodLimit}{128}
\newcommand{\nAPlaces}{17}
\newcommand{\nAPlanFrozen}{30 December 2026, 20:53 UTC}
\newcommand{\nAPlantSame}{0.090}
\newcommand{\nARLBatchA}{1}
\newcommand{\nARLBatchB}{64}
\newcommand{\nARLBatchC}{2,048}
\newcommand{\nARangeHFifteenHi}{999}
\newcommand{\nARangeHFifteenLo}{$-$999}
\newcommand{\nAReadInnerExp}{56}
\newcommand{\nARealFourBCalls}{37,099}
\newcommand{\nARealFourBSmallCalls}{34,315}
\newcommand{\nARealPairAll}{89,777}
\newcommand{\nARealPairClaim}{87,477}
\newcommand{\nARealPairDiffer}{1,898}
\newcommand{\nARealPairForeign}{2,300}
\newcommand{\nARealPairOutside}{2,300}
\newcommand{\nARealPairTexts}{89,777}
\newcommand{\nARealPlain}{300}
\newcommand{\nARealROMalformed}{43,423}
\newcommand{\nARealROMalformedDiffer}{39,206}
\newcommand{\nARealROTopChanges}{1,495}
\newcommand{\nARealROnoCall}{5,000}
\newcommand{\nARecountGap}{48.375}
\newcommand{\nARegressFiles}{671}
\newcommand{\nARegressHeld}{171}
\newcommand{\nARegressLink}{8}
\newcommand{\nAReqCompiled}{31}
\newcommand{\nAReqTotal}{35}
\newcommand{\nASEightyFiveBlocks}{11}
\newcommand{\nASEightyFiveBuilt}{85}
\newcommand{\nASEightyFiveFreezeSha}{3f5abc1f}
\newcommand{\nASEightyFiveLayers}{10}
\newcommand{\nASEightyFiveRefused}{2}
\newcommand{\nASigMax}{5}
\newcommand{\nASimInputs}{2,639,482}
\newcommand{\nASimRandom}{51,000}
\newcommand{\nASimStructured}{2,588,482}
\newcommand{\nAStdnumVersion}{2.2}
\newcommand{\nAStmtSha}{4d36b090aae0}
\newcommand{\nAStreamOneAdded}{7}
\newcommand{\nAStreamOneCalls}{146,626}
\newcommand{\nAStreamOneFit}{43}
\newcommand{\nAStreamOneFitA}{28}
\newcommand{\nAStreamOneFitB}{15}
\newcommand{\nAStreamOneLayers}{43}
\newcommand{\nAStreamOneNo}{7}
\newcommand{\nAStreamOneRatio}{1.19}
\newcommand{\nAStreamOneRules}{50}
\newcommand{\nAStreamTwoAdded}{15}
\newcommand{\nAStreamTwoRatio}{1.42}
\newcommand{\nAStructAll}{$10^{5}$}
\newcommand{\nAStructBases}{100}
\newcommand{\nATheoremCount}{11}
\newcommand{\nAThmAssumptions}{8}
\newcommand{\nATimeElaborated}{01:45}
\newcommand{\nATimeHead}{09:54}
\newcommand{\nATimeMove}{09:21}
\newcommand{\nATimeNarrowFirst}{05:14}
\newcommand{\nATimeNarrowLast}{09:54}
\newcommand{\nATimeScale}{01:55}
\newcommand{\nATimeTemplates}{01:53}
\newcommand{\nATimeVeto}{08:15}
\newcommand{\nATmax}{4,096}
\newcommand{\nATrainedRows}{128}
\newcommand{\nATrustCommit}{1cfa9a72}
\newcommand{\nATrustEsha}{eabe5625}
\newcommand{\nATrustFNsha}{2e185da5}
\newcommand{\nATrustFilesAll}{1,190}
\newcommand{\nATrustFilesSame}{1,187}
\newcommand{\nATrustLayerTensors}{11}
\newcommand{\nATrustMarkRow}{151,669}
\newcommand{\nATrustReadsha}{9dd77beb}
\newcommand{\nATrustRowsFrom}{151,670}
\newcommand{\nATrustRowsTo}{151,797}
\newcommand{\nATrustTensors}{398}
\newcommand{\nAVetoBits}{8}
\newcommand{\nAVetoSumExp}{40}
\newcommand{\nAWeakestMu}{785}
\newcommand{\nAWeakestToken}{1}
\newcommand{\nAWfifteenCount}{12}
\newcommand{\nAWsixteenCount}{6}
\newcommand{\nCAllCalls}{34{,}769}
\newcommand{\nCAllLogits}{401}
\newcommand{\nCChoiceFit}{76.3}
\newcommand{\nCChoiceFitLong}{90.3}
\newcommand{\nCChoiceLibraryFit}{77.3}
\newcommand{\nCChoiceLibraryFitLong}{84.3}
\newcommand{\nCChoiceLibraryNone}{84}
\newcommand{\nCChoiceLibraryNoneLong}{82.7}
\newcommand{\nCChoiceNone}{93.7}
\newcommand{\nCChoiceNoneLong}{80.7}
\newcommand{\nCCutLists}{28}
\newcommand{\nCCutListsNumber}{99}
\newcommand{\nCElseJointRules}{72.9}
\newcommand{\nCElsePublicRight}{76.6}
\newcommand{\nCElseTrainedChanged}{713}
\newcommand{\nCElseTrainedLogits}{99.4}
\newcommand{\nCElseTrainedRight}{76.2}
\newcommand{\nCElseTrainedRules}{77.4}
\newcommand{\nCElseTrainedToken}{9.7}
\newcommand{\nCFarRight}{74.8}
\newcommand{\nCFarRules}{23}
\newcommand{\nCFurtherInstalled}{64}
\newcommand{\nCFurtherRight}{63}
\newcommand{\nCFurtherRules}{77}
\newcommand{\nCGroups}{1{,}166}
\newcommand{\nCHoldEither}{108}
\newcommand{\nCHoldOwn}{20}
\newcommand{\nCHoldScript}{88}
\newcommand{\nCHoldUnknown}{24}
\newcommand{\nCMarkPlain}{76{,}911}
\newcommand{\nCMarkPlainWins}{2}
\newcommand{\nCMarkWins}{0}
\newcommand{\nCMarkWritten}{119{,}046}
\newcommand{\nCNearGroups}{20}
\newcommand{\nCNearRight}{76.4}
\newcommand{\nCNearRules}{9}
\newcommand{\nCOneAllRules}{26.8}
\newcommand{\nCOneFalseCalls}{3.4}
\newcommand{\nCOneFalseCallsAll}{15.7}
\newcommand{\nCOneInstalled}{15}
\newcommand{\nCOneKinds}{50}
\newcommand{\nCOneListsFifty}{66.7}
\newcommand{\nCOneLowRank}{81.4}
\newcommand{\nCOneLowRankListsFifty}{83.3}
\newcommand{\nCOneOutside}{81.1}
\newcommand{\nCOnePairs}{86}
\newcommand{\nCOneRequests}{88.6}
\newcommand{\nCOneRequestsGood}{92}
\newcommand{\nCOneRestCalls}{2}
\newcommand{\nCOneRestWrong}{1.1}
\newcommand{\nCOneRight}{13}
\newcommand{\nCOneRuleLongInstalled}{99.4}
\newcommand{\nCOneRulesLong}{86.9}
\newcommand{\nCOneRulesLongInstalled}{88.6}
\newcommand{\nCOneRulesLongInstalledTokens}{815}
\newcommand{\nCOneRulesLongListsFifty}{50}
\newcommand{\nCOneRulesShortInstalled}{55.3}
\newcommand{\nCOneTenKinds}{2}
\newcommand{\nCOneTenLow}{12.5}
\newcommand{\nCOneTokens}{40}
\newcommand{\nCOneTooManyStates}{24}
\newcommand{\nCOneTrained}{76}
\newcommand{\nCOneTrainedInstalled}{82.2}
\newcommand{\nCOneWrongResult}{3.3}
\newcommand{\nCPublicGeneral}{76.4}
\newcommand{\nCQuestions}{2{,}994}
\newcommand{\nCRowsMade}{84}
\newcommand{\nCRowsNothing}{93.8}
\newcommand{\nCRowsTasks}{96.5}
\newcommand{\nCRowsTheme}{75}
\newcommand{\nCSecondsLibrary}{3.9}
\newcommand{\nCSecondsRules}{52}
\newcommand{\nCSecondsSecond}{2.7}
\newcommand{\nCSpeedLibrary}{13.2}
\newcommand{\nCSpeedPublic}{18.3}
\newcommand{\nCSpeedSecond}{15.0}
\newcommand{\nCThreeAllRules}{48.3}
\newcommand{\nCThreeAloneMinutes}{2.6}
\newcommand{\nCThreeAloneMost}{14.5}
\newcommand{\nCThreeAskInstalled}{32}
\newcommand{\nCThreeFalseCalls}{1.6}
\newcommand{\nCThreeGeneralList}{76.9}
\newcommand{\nCThreeInstalled}{32}
\newcommand{\nCThreeKinds}{50}
\newcommand{\nCThreeListsFifty}{82.8}
\newcommand{\nCThreeLowRank}{70.2}
\newcommand{\nCThreeLowRankListsFifty}{90.6}
\newcommand{\nCThreeOtherWords}{55.7}
\newcommand{\nCThreeOutside}{61.8}
\newcommand{\nCThreePairs}{68.5}
\newcommand{\nCThreeRequests}{75.3}
\newcommand{\nCThreeRequestsGood}{75.9}
\newcommand{\nCThreeRestCalls}{5.3}
\newcommand{\nCThreeRestWrong}{4.2}
\newcommand{\nCThreeRight}{31}
\newcommand{\nCThreeRightShare}{62}
\newcommand{\nCThreeRuleLongInstalled}{97.5}
\newcommand{\nCThreeRulesLong}{83.9}
\newcommand{\nCThreeRulesLongInstalled}{84.1}
\newcommand{\nCThreeRulesLongInstalledTokens}{972}
\newcommand{\nCThreeRulesLongListsFifty}{35.9}
\newcommand{\nCThreeRulesShortInstalled}{50}
\newcommand{\nCThreeSilentAnswers}{60}
\newcommand{\nCThreeSilentMadeUp}{41}
\newcommand{\nCThreeSlipShare}{17.4}
\newcommand{\nCThreeStorable}{34}
\newcommand{\nCThreeStorableRight}{31}
\newcommand{\nCThreeStorableShare}{91.2}
\newcommand{\nCThreeTenKinds}{5}
\newcommand{\nCThreeTenLow}{7.5}
\newcommand{\nCThreeTitleWords}{94.8}
\newcommand{\nCThreeTokens}{45}
\newcommand{\nCThreeTurnsLong}{79.8}
\newcommand{\nCThreeTurnsLongTokens}{375}
\newcommand{\nCThreeTurnsShort}{65.5}
\newcommand{\nCThreeWrongResult}{1.1}
\newcommand{\nCTwoAllRules}{40.7}
\newcommand{\nCTwoBareInstalled}{94}
\newcommand{\nCTwoBareKinds}{127}
\newcommand{\nCTwoBareRequests}{54.3}
\newcommand{\nCTwoBareRight}{93}
\newcommand{\nCTwoCheckWord}{68.4}
\newcommand{\nCTwoFalseCalls}{5.2}
\newcommand{\nCTwoInstalled}{99}
\newcommand{\nCTwoKinds}{132}
\newcommand{\nCTwoLineRejected}{17.8}
\newcommand{\nCTwoLineWrong}{27}
\newcommand{\nCTwoListsBeyond}{19}
\newcommand{\nCTwoListsFifty}{89.9}
\newcommand{\nCTwoListsFiftyNumber}{99}
\newcommand{\nCTwoLowRank}{55.1}
\newcommand{\nCTwoLowRankListsFifty}{93.9}
\newcommand{\nCTwoNoCheckWord}{44.2}
\newcommand{\nCTwoOutside}{54.3}
\newcommand{\nCTwoPairs}{43.5}
\newcommand{\nCTwoRequests}{54.2}
\newcommand{\nCTwoRequestsGood}{54.7}
\newcommand{\nCTwoRestCalls}{9}
\newcommand{\nCTwoRestWrong}{5.6}
\newcommand{\nCTwoRight}{98}
\newcommand{\nCTwoRuleLongInstalled}{93.3}
\newcommand{\nCTwoRulesLong}{80.4}
\newcommand{\nCTwoRulesLongInstalled}{82.1}
\newcommand{\nCTwoRulesLongInstalledTokens}{1{,}780}
\newcommand{\nCTwoRulesLongListsFifty}{19.2}
\newcommand{\nCTwoRulesShortInstalled}{25.4}
\newcommand{\nCTwoTenLoss}{4.7}
\newcommand{\nCTwoTokens}{47}
\newcommand{\nCTwoTurnsLong}{85.7}
\newcommand{\nCTwoTurnsLongFalse}{19.8}
\newcommand{\nCTwoTurnsShort}{75.7}
\newcommand{\nCTwoTurnsShortFalse}{14.5}
\newcommand{\nCTwoWrongListsFifty}{26.3}
\newcommand{\nCTwoWrongResult}{3.7}
\newcommand{\nROneRequests}{87.2}
\newcommand{\nROneRestWrong}{0.4}
\newcommand{\nRThreeRequests}{72.7}
\newcommand{\nRThreeRestWrong}{0}
\newcommand{\nRThreeSilentAnswers}{77}
\newcommand{\nRThreeSilentMadeUp}{2}
\newcommand{\nRTwoRequests}{56.3}
\newcommand{\nRTwoRestWrong}{3.3}
\newcommand{\nRTwoTenAlone}{75}
\newcommand{\nRTwoTenEnd}{55.2}
\newcommand{\nRTwoTenLoss}{19.8}
\providecommand{\markA}[1]{\textsf{\small[#1]}}
\hypersetup{pdftitle={A language model that adds skills to its own weights, with proof that nothing else changes},pdfauthor={Tejasvi Singh Tomar},pdfkeywords={language models, self-modification, weight editing, compiled programs, tool use, formal verification, Lean, prompt tuning}}
\title{A language model that adds skills to its own weights,\\ with proof that nothing else changes}
\author{Tejasvi Singh Tomar\\[2pt] \normalsize ORCID \href{https://orcid.org/0000-0003-4668-3639}{0000-0003-4668-3639}}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Language models have begun to rewrite their own weights. Such changes are kept if they pass tests, which cannot show what else changed. We let the public model Qwen3-4B add skills to its own file, with a proof that nothing else changes. Told a rule in plain words, the model writes a program, and a compiler turns it into added layers that the model calls with a special token. We prove in Lean, once for all programs of a limited class, that the output on a text depends only on the text and the programs that it calls, and that the answer of a called program, if any, is the model's first choice for the next token. So a new skill changes nothing on a text that does not call it. The proof covers texts of at most 4,096 tokens, with at least 17 before the first special token, and assumes tested rules of the machine's arithmetic. Ordinary training changed the model's choice at \nCElseTrainedToken\% of the positions of unrelated texts; on texts that do not call them, added programs changed none of \nCAllLogits{} billion logits (those of the new tokens aside). In a first test the model learned only \nCOneRight{} of \nCOneKinds{} everyday rules, mostly because our software could not store its programs; after a repair it learned \nCThreeRight{} of \nCThreeKinds{} others. There an answer takes \nCThreeTokens{} tokens (\nCThreeRulesLongInstalledTokens{} for the public model with all rules in its prompt), and \nCThreeListsFifty\% of the requests with 50 inputs are all right (\nCThreeRulesLongListsFifty\%). The weak point is choosing a program from a list in the prompt: \nCThreeRequests\% of the requests are right in the second test, and only \nCTwoRequests\% for a library of number formats, of which it learned \nCTwoRight{} of \nCTwoKinds{} rules. On requests with one input the public model that reads all rules and thinks is as accurate or better. No proof says if a program does what a person meant.
\end{abstract}
\section{Introduction}\label{sec:introduction}

Language models have begun to rewrite their own weights. In five recent studies a model edits itself and keeps an edit that does better on sample problems \citep{fan2026rewrite,zhang2026selfwrite,ling2026selfwsp,fan2026embodied,wu2026rsi}. Such a test does not show what else has changed, and much can. When we trained the public model of this paper on 50 rules, its score on general questions moved only from \nCElsePublicRight\% to \nCElseTrainedRight\%. But on texts that have nothing to do with the rules \nCElseTrainedLogits\% of its output numbers changed, and at \nCElseTrainedToken\% of the positions it would choose another token (Section~\ref{sec:results-other}). An edit that made a model refuse attacks also raised its refusals of harmless requests from 9.3\% to 28.0\% \citep{sun2026agents}. When models were trained on one narrow area, only about 7 to 36\% of the decisions that changed lay in it \citep{usama2026envelopes}.

An old idea would settle this. Schmidhuber's G\"odel machine rewrites itself only after it has found a proof that the rewrite is useful \citep{schmidhuber2003goedel}. A modern successor gives up the proof, because ``proving that most changes are net beneficial is impossible in practice'' \citep{zhang2025darwin}. We keep the proof and ask for less. We do not prove that a change is useful. We prove that it adds one skill and changes nothing on any text that does not call it. For a limited class of skills this can be done today with a public model, Qwen3-4B \citep{yang2025qwen3}. We know of no earlier model that extends its own weights under such a proof (Section~\ref{sec:related}).

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{figures/fig1_loop.pdf}
\caption{One skill, from the rule in words to its use (a made-up example). In step~4 the model writes the input \texttt{43}, the name \texttt{RC} and the mark (the triangle), and the program writes the next token. The lower box holds for texts of at most \nATmax{} tokens with at least \nAFirstMark{} before the first mark, under the tested rules of arithmetic.}
\label{fig:loop}
\end{figure}

\paragraph{What the model does.} A skill here is a function of a short written input whose answer is one token, such as the check digit of a number. The model is told the rule in plain words, with three worked examples, and writes a Python function for it in several separate conversations (Figure~\ref{fig:loop}). A script keeps a function on which enough conversations agree and runs it on many inputs to make a small table of it. A compiler writes the table into added layers in front of the model's own. From then on the model can call the program: it writes the input, the program's name and a special token, the \emph{mark}, and the program writes the next token. Only the added layers, the embeddings of the mark and of \nATrainedRows{} other unused tokens, and the mark's row in the output matrix are new. No other weight of the public model changes. The \nATrainedRows{} tokens stand in the prompt. Trained once, they teach the model to call any program.

\paragraph{What is proven.} Our earlier paper proved for one skill at a time that nothing else changes \citep{tomar2026skills}. Here one theorem covers all well-formed programs that the compiler accepts, and as many as fit into one file. It is proven in Lean \citep{moura2021lean}, a system whose small core checks every step. The output of the model on a text, down to the last bit, depends only on the text and on the programs that the text calls, and the answer of a called program, if it gives one, is the model's first choice for the next token. So a new program changes nothing on a text that does not call it, and neither does its removal. A text without the new tokens gets the output of the public model, apart from the logits of these tokens. The theorem covers texts of at most \nATmax{} tokens with at least \nAFirstMark{} before the first mark, and it assumes rules of 16-bit arithmetic that we tested and did not prove (Sections~\ref{sec:proven} and~\ref{sec:limits}). Whether a program does what the person meant, and whether the model picks the right one, can only be tested. The list of programs is part of the prompt, so a longer list can change the model's choice.

\begin{table}[t]
\centering\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
 & \multicolumn{2}{c}{first test} & \multicolumn{2}{c}{second test} & \multicolumn{2}{c}{library} \\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(l){6-7}
 & our file & public & our file & public & our file & public \\
\midrule
rules & \nCOneKinds & & \nCThreeKinds & & \nCTwoKinds & \\
programs installed & \nCOneInstalled & & \nCThreeInstalled & & \nCTwoInstalled & \\
programs right & \nCOneRight & & \nCThreeRight & & \nCTwoRight & \\
\addlinespace
new requests answered right, in \% & \textbf{\nCOneRequests} & \textbf{\nCOneRulesLongInstalled} & \nCThreeRequests & \textbf{\nCThreeRulesLongInstalled} & \nCTwoRequests & \textbf{\nCTwoRulesLongInstalled} \\
tokens for an answer & \textbf{\nCOneTokens} & \nCOneRulesLongInstalledTokens & \textbf{\nCThreeTokens} & \nCThreeRulesLongInstalledTokens & \textbf{\nCTwoTokens} & \nCTwoRulesLongInstalledTokens \\
50 inputs in one request, all right, in \% & \textbf{\nCOneListsFifty} & \nCOneRulesLongListsFifty & \textbf{\nCThreeListsFifty} & \nCThreeRulesLongListsFifty & \textbf{\nCTwoListsFifty} & \nCTwoRulesLongListsFifty \\
\addlinespace
rules without a program: the model calls one, in \% & \nCOneRestCalls & & \nCThreeRestCalls & & \nCTwoRestCalls & \\
rules without a program: it gives an answer, in \% & \nCOneRestWrong & & \nCThreeRestWrong & & \nCTwoRestWrong & \\
\addlinespace
\multicolumn{7}{@{}l}{\emph{after the later correction (Section~\ref{sec:results})}} \\
new requests answered right, in \% & \nROneRequests & & \nRThreeRequests & & \nRTwoRequests & \\
rules without a program: it gives an answer, in \% & \nROneRestWrong & & \nRThreeRestWrong & & \nRTwoRestWrong & \\
\bottomrule
\end{tabular}
\caption{The main numbers, with all programs of a test installed. ``Public'' is the public model with all rules in its prompt and with thinking, on the same requests; of each such pair the better value is bold. Requests are for rules with a program, except in the lines on rules without one, where the model should say that nothing fits. For the library \nCCutLists{} of the public model's \nCCutListsNumber{} answers for 50 inputs were cut off at our limit of 24,576 tokens.}
\label{tab:main}
\end{table}

\paragraph{What the tests gave.} We tested the whole procedure twice, on rules that had played no part in its development and with targets written down before. The first test, on \nCOneKinds{} everyday rules from a separate AI agent, missed its main target, a right program for 80\% of the rules: \nCOneInstalled{} programs were installed and \nCOneRight{} were right. The fault was mostly ours: the model had written a right function for every rule, but for \nCOneTooManyStates{} rules our software could not store it. We repaired this. The second test, on \nCThreeKinds{} other rules, gave \nCThreeInstalled{} programs, \nCThreeRight{} of them right. Its target for learning counted only the \nCThreeStorable{} rules that our software can store at all, and was met, with \nCThreeStorableShare\% of these and \nCThreeRightShare\% of all rules. The target for requests, 90\% right for the rules with a right program, was met only in the first test, with \nCOneRequestsGood\%; Section~\ref{sec:results} names two more misses. A public library of number formats shows the weak point. The model learned \nCTwoRight{} of its \nCTwoKinds{} rules, but it answers only \nCTwoRequests\% of the requests right, because it often names a wrong line of its list of programs or refuses the right one, most often when a request uses other words. On requests with one input the programs bring shorter answers but no gain in accuracy: the public model that reads all rules and thinks at length is as accurate in the first test and more accurate in the others (Table~\ref{tab:main}). The gain comes with many inputs, for example 50 numbers that each need a check digit. Every step of a long thought can fail, and over 50 inputs the errors add up, while a program gives the same answer every time. In the second test our file gets all 50 right in \nCThreeListsFifty\% of such requests, the public model in \nCThreeRulesLongListsFifty\%.
\section{What is proven}
\label{sec:proven}

\paragraph{The words.} The \emph{base model} is the public model, here Qwen3-4B, with its certificates (Figure~\ref{box:hypotheses}).
A \emph{file} is the base model's own layers, unchanged, behind added layers that hold the installed programs: the reading layer and
the gate layers (Section~\ref{sec:layers}). Each program occupies its own \emph{units} there, hidden units of the layers' feed-forward
parts. A file is \emph{valid} if its added layers are exactly what the compiler builds from its programs and pass the compiler's
checks. A \emph{text} is the prompt and the tokens written so far; it \emph{calls} a program when the program's name stands just before
a mark, whatever stands before the name, malformed inputs included; the program answers with one token or gives no answer. The theorems
speak about the texts of the \emph{domain}: at most \nATmax{} tokens, at least \nAFirstMark{} tokens before the first mark, and every
token but the mark \emph{ordinary}, that is, covered by the table certificate, which holds on every model of this paper
(Appendix~\ref{app:trust}). The \emph{hidden state} at a position is the vector one layer passes to the next.

\paragraph{In one sentence.} If a text of the domain calls the same programs in two valid files of the same base model and
certified answers, both give the same output, bit for bit, at every position, whatever else is installed.

\begin{theorem}[main]\label{thm:main}
Let two files be valid for the same base model, the same reading layer and the same certified answers, and let the assumptions of Figure~\ref{box:hypotheses} hold. On every
text of the domain that calls the same set of programs in both files, the two files give the same logits, bit for bit, at every
position.
\end{theorem}

\begin{theorem}[correct answers]\label{thm:correct}
On every text of the domain, at every mark at which the text calls a program of a valid file: if the program answers, its answer is one
of the certified answers (on Qwen3-4B, one of the \nAAnswerTokens{} answer tokens) and has the strictly largest logit at the mark, all logits finite; if the program gives no answer,
nothing is written, that is, every entry of the hidden state that the base model's first layer receives at the mark is finite and at
most 1 in size. The same
bound holds at a mark whose preceding token names no program of the file.
\end{theorem}

An answer vector has entries of size $\nAAnswerUmax\cdot 2^{\nAAnswerExp}$ (Appendix~\ref{app:writer}), so entries of at most 1 vanish
beside it. In Theorem~\ref{thm:main}, the placements, depths and programs not called are arbitrary.

\paragraph{Corollaries.}
\begin{description}
\item[Nothing else changes.] On every text without the mark of at most \nATmax{} tokens, a valid file gives the base model's logits, bit for
  bit, at every position. On a text of the domain that calls none of its programs, a file gives the logits of the same file without
  programs.
\item[Later installations.] The files that the compiler makes of the programs $P_1,\dots,P_k$ and of $P_1,\dots,P_j$, each at its least depth, give the same
  logits on every text of the domain that calls none of $P_{j+1},\dots,P_k$. So guarantees survive later installations, and each
  installation checks only the new program.
\item[Removal.] Zeroing the units of any program gives a valid file whose logits on every text of the domain that does not call that
  program are those of the file before. In a file of fixed depth (Section~\ref{sec:capacity}), removing the program installed last gives
  back the earlier file, byte for byte.
\item[The changed file, with the new tokens masked.] The changed file of Section~\ref{sec:teaching} has new embeddings for the mark
  and its \nATrainedRows{} trained tokens, and a new output row for the mark. By the general theorem (\texttt{silence\_public}), on every text of at most \nATmax{} tokens without these
  \nANewTokens{} new tokens, every logit of every other token has exactly the public model's bits at every position; the new tokens' own
  logits are not covered. This needs one more property of the machine (Figure~\ref{box:hypotheses}), tested at all
  \nAClauseMatrices{} matrices of Qwen3-4B (Appendix~\ref{app:trust}). Outside Lean it follows, since the sampler, with the new tokens masked, sees only these bit-identical logits, that every token
  chosen on such a text, greedy or sampled with the same seed, equals the public model's choice with them masked (measured in Section~\ref{sec:results}).
\end{description}

\paragraph{What the theorem does not say.} It is about the program's tables, not what their author meant; it does not say which
program the model calls or on which texts, nor what it writes where a program gives no answer, nor that the logits at or after a mark are the base model's; it covers
only batch size 1, on machines that meet the assumptions of Figure~\ref{box:hypotheses}
(Section~\ref{sec:limits}).

\begin{figure}[tp]
\noindent\fbox{\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}\footnotesize
\textbf{What the theorem assumes} (details: Appendix~\ref{app:statements}). \markA{machine} tested, not proven; \markA{model} proven
or decided once for the base model; \markA{file} checked for each file.

\smallskip
\textbf{The machine.}
\markA{machine} Operations round to nearest, sums of up to 24 significant bits are exact, and the norm and the attention stay within
stated bounds (the earlier paper's second contract), at the file's shapes and for texts of up to \nATmax{} tokens, also step by step
with a cache of keys and values; tested at Qwen3-4B's shapes (Appendix~\ref{app:trust}).
\markA{machine} At every shape of the file's matrices, identical rows of a weight matrix give identical outputs, to the last bit (used
for the reading layer's keys).
\markA{machine} At every shape, an output entry of a matrix product depends only on its own weight row (used only for the changed
file, at the output head).

\smallskip
\textbf{The base model.}
\markA{model} The table certificate: every ordinary token's embedding lies far on the negative side of one direction.
\markA{model} For each certified answer (on Qwen3-4B, each of the \nAAnswerTokens{} answer tokens), its answer vector written at the
mark gives it the strictly largest logit when the other entries are bounded.
\markA{model} The reading layer, certified once, leaves at each mark exactly the codes of the tokens at the \nAPlaces{} places before it.
\markA{model} The mark meets conditions that are checked once (Appendix~\ref{app:statements}).
\markA{model} The base model's Lean data are the published checkpoint, byte for byte, by a data check with trusted code
(Appendix~\ref{app:trust}).

\smallskip
\textbf{The file.}
\markA{file} The programs are well formed, and the file's units are exactly what the compiler makes of them; an installation checks
only the new program, by Lean's kernel or by compiled code, which is then trusted.
\markA{file} The stored layer files are, byte for byte, the units that Lean computes (their reader is trusted), and the weight file that
the machine runs is checked tensor by tensor (Appendix~\ref{app:trust}).

\smallskip
\textbf{The texts.} At most \nATmax{} tokens, every token but the mark ordinary, and at least \nAFirstMark{} tokens before the first
mark; a text without the mark needs only the first two.
\end{minipage}}
\caption{What the main theorem assumes.}
\label{box:hypotheses}
\end{figure}

\paragraph{Scope and instances.} The theorem covers every file that the compiler accepts whose programs are well
formed (a decidable check per program, which the compiler itself does not make; Appendix~\ref{app:statements}). We applied it in Lean to three real files:
on Qwen3-4B, the file with \nASEightyFiveBuilt{} programs, which a script, not the model, wrote from the code of the library
python-stdnum (Appendix~\ref{app:refuses}), and the file with \nAFourBPrograms{} programs; and, on the model of
Section~\ref{sec:teaching} with its trained embeddings, the file of the first test, whose \nCOneInstalled{} programs the model wrote
itself. On every text of the domain, the answer of a called program, if it gives one, is the model's first choice for the next token, and
removing the last program, or in the second file the two programs with sums, leaves the logits of
every text that does not call them unchanged. So the model's own programs, installed in its own weights, are proved to be computed exactly as written on
every such text, and the last one removable. All three proofs rest on the three standard axioms alone, with only the two machine assumptions
left, tested at Qwen3-4B's shapes (Appendix~\ref{app:trust}); byte comparisons outside the proofs show that each file
in them is the real file (Appendix~\ref{app:statements}). The same two theorems hold, on the same axioms and assumptions,
for the first test's file on the model with the corrected rows that we recommend for use (Appendix~\ref{app:data}). Separately from the proof, two independent complete runs found \nAFileExhaustive{} of the \nASEightyFiveBuilt{} programs
equal to python-stdnum on all \nAFileExhaustiveOperands{} of their possible inputs, and an exact check of the state machines carries
this to every text (Appendix~\ref{app:library}); with the theorem, wherever python-stdnum gives an answer to a call
of these \nAFileExhaustive{}, their file's first choice is that answer, on every text of the domain, under the two machine assumptions. The other \nAFileSampled{} were compared on samples. For Qwen3-0.6B we report tests only
(Section~\ref{sec:decisive}).

All \nATheoremCount{}{} theorems of
Appendix~\ref{app:statements} are proved, each on Lean's three standard axioms only.

\section{From a program to layers}
\label{sec:layers}

The compiler turns one program into units in the added layers of a file. The pattern of the units is fixed; the program's tables give
the numbers.

\subsection{What a program may be}
\label{sec:language}

A program answers a call with one token. A text calls a program wherever the program's name stands just before a mark; a
\emph{well-formed call} is the text that the program is written for: a token that is not one of the input's characters (a newline,
say), the input with one token per character, the name and the mark. The input has 1 to \nAOperandPlaces{} characters, digits,
letters and the signs \texttt{( ) : - \#} (on Qwen3-4B also \texttt{/} and \texttt{.}). The answer is one of the base model's
\nAAnswerTokens{} answer tokens (digits, letters and a few words, Appendix~\ref{app:writer}), or none: a program must give no answer
if it sees that the call is malformed, and then the writer adds nothing at the mark: the program's codes stay there, each at most 1 in size
(Theorem~\ref{thm:correct}), and the next token is the model's own choice. A program is a \emph{state machine} with at most
\nAMaxStates{} states after any place, or a \emph{sum program}: up to \nAMaxSums{} sums of whole numbers chosen by place and character,
such as a weighted sum of digits, with a table from their values, at most \nAMaxCombos{} combinations, to the answer. Its
\emph{author}, a person or a model, writes it as a short Python program with test inputs and a reference function; a front end turns
it into tables and checks them against that function. Tasks that copy or compare
arbitrary characters, or count without bound, fit neither kind and are refused with a reason.

\subsection{State machines}
\label{sec:templates}

\begin{figure}[t]
\centering
\includegraphics[width=0.8\linewidth]{figures/fig3_layers.pdf}
\caption{A well-formed call of \texttt{CG} (a six-digit number modulo 7) in the Qwen3-4B file of
Section~\ref{sec:decisive}; \texttt{M} is the mark, and the answer \texttt{6} gets the strictly largest logit, all logits finite.}
\label{fig:layers}
\end{figure}

Figure~\ref{fig:layers} follows a call of a state machine. The first added layer, the \emph{reading layer}, is the same in every
file of a base model and fixed before any program is installed. Its \nAPlaces{} attention heads copy the tokens at the places before the mark
(the name, \nAOperandPlaces{} input places and the delimiter place) to the mark, where one unit for each token that may stand at a
place, the token's \emph{recogniser}, writes a code if its token stands there. Heads and recognisers are certified once for the base model. A
token that no recogniser accepts, an earlier mark included, reads as ``any other token''; a text needs only \nAFirstMark{} tokens before
its first mark. The \emph{gate layers} hold the programs.
Every unit of a program reads only codes at the mark and adds exactly 0 unless the program's name stands at the name place: this
\emph{name veto} keeps the programs of a file apart. A state machine becomes units that compose the transitions of neighbouring
places, then of neighbouring pairs of places, and so on, so that few layers suffice, carrying the state so far as a code. In the last gate layer the
\emph{writer} adds the certified answer vector of the answer, or nothing; the answer certificates, made once for the base model by the method
of the earlier paper~\citep{tomar2026skills}, guarantee that the answer then has the strictly largest logit. All
arithmetic at the mark is exact under the assumptions of Figure~\ref{box:hypotheses}, and away from the mark every added unit adds 0
(Appendix~\ref{app:compiler}).

\subsection{Sum programs}
\label{sec:formb}

A sum program becomes units that form its sums from the codes and look their values up in stages: each stage joins at most
\nAJoinLimit{} combinations of values into a new index, and a single sum may instead be reduced modulo a period of at most
\nAPeriodLimit{}. One of the held-out programs of Section~\ref{sec:decisive} asks whether a knight can move from the first chess square
to the second, as in \texttt{g1f3}. Its two sums are the differences of the letters and of the digits, each from \nAKnightLo{} to
\nAKnightHi{}. The compiler groups the values of each sum into \nAKnightClasses{} classes, as the table needs them (a difference of 1
in either direction, of 2, or any other), and one stage joins the \nAKnightJoint{} combinations of classes into the \nAKnightOut{}
answers; the program takes \nAKnightLayers{} added layers.

\subsection{Capacity and depth}
\label{sec:capacity}

A file's \emph{depth}, its number of added layers, is chosen when the file is made and stays the same as programs are installed; a
program that does not fit is refused. The depths of the files of Section~\ref{sec:extension} were fixed in advance: \nAStreamOneAdded{}
added layers for the first test (\nAStreamOneLayers{} layers instead of \nAHostLayers{}, $\times$\nAStreamOneRatio{}) and
\nAStreamTwoAdded{} for the library ($\times$\nAStreamTwoRatio{}). In \nAOrdersFurther{} random arrival
orders of programs built before the tests began, no program was refused at these depths; with one layer fewer, \nAOrderRefusedOne\%
and \nAOrderRefusedTwo\% of the orders had a refusal (Appendix~\ref{app:depth}). Installing a program takes seconds and its proof
minutes: the compiler builds and checks a program's layers in a median of \nACompileMed{}~s (at most \nACompileSecondsMax{}~s, over the
\nACompiled{} programs of Section~\ref{sec:decisive}), and Lean's kernel checks the certificate of a program of the file with \nASEightyFiveBuilt{} programs in a median of
\nAPcMedMin{} minutes, \nAPcBigMin{} for the largest and at most \nAPcMaxMin{}, on one core with at most \nAPcPeak{}~GiB,
and that of a program with sums in at most \nAPcSumMaxMin{} and \nAPcSumPeakMax{}~GiB (Appendix~\ref{app:deviations}).

\subsection{A test of the compiler alone}
\label{sec:decisive}

Before any experiment of this paper, the compiler, fixed by a checksum, was tested on Qwen3-0.6B against a target fixed in writing before
any program was compiled (\nAPlanFrozen). Every part of the target was met: \nAReqCompiled{} of the \nAReqTotal{} one-line requests of the earlier paper and
\nANewCompiled{} of \nANewTotal{} new programs compiled without hand work; all \nABlockPass{} added layers passed the earlier paper's
check of added layers; all \nASimInputs{} inputs were answered right both in an exact simulator of the arithmetic that the proofs assume and in
the real model; no program needed more than \nAMaxLayers{} added layers. A separate AI agent recounted every number and found no
discrepancy. \nAHeldCompiled{} of \nAHeldTotal{} further programs, written after the target by an AI agent that had not seen the compiler,
compiled unchanged, and all \nAHeldSimInputs{} of their inputs were answered right. On Qwen3-4B the first two files, with
\nAFourBProgramsSmall{} and \nAFourBPrograms{} programs, gave the right answer to every call of their tests that has one, in the simulator and on the
real model, and agreed bit for bit on all \nARealPairAll{} texts of the smaller file's test, after calls of the larger file's two extra programs
were renamed to an unused name; these runs were recounted too. Appendix~\ref{app:compiler} gives the details, the refusals, the programs that a script wrote from the library's code, and the next steps.
\section{Teaching the model to call programs}\label{sec:teaching}

The added layers answer a call, but the model has to write the call. A model that is trained to do so may also change its other answers. We change only rows of unused tokens: the embeddings of \nANewTokens{} of them and the mark's row in the output matrix. Trained embeddings of this kind are known as prompt tuning \citep{lester2021power}.

\paragraph{The trained tokens.} The tokenizer of Qwen3-4B leaves 267 token numbers without a text. We train the embeddings of \nATrainedRows{} of them, called the \emph{trained rows} below. One more token is the mark that ends a call. On a text of at most \nATmax{} tokens without these \nANewTokens{} new ones every other token keeps the logit that the public file gives it, bit for bit (Section~\ref{sec:proven}). When no list of programs stands in the prompt, the new tokens are masked, and then every chosen token is the one that the public model chooses under the same mask. ToolkenGPT \citep{hao2023toolkengpt} trains one vector for every outside tool of a frozen model. Our rows are trained once for all programs, and a later program needs only a name and a line of text.

\paragraph{The form of an answer.} The system message contains 64 of the trained tokens and the list of installed programs, one line for each. A line begins with the program's name, two letters that are one token. The other 64 trained tokens stand at the end of the prompt. The model answers in a fixed form (Figure~\ref{fig:loop}, step~4). It says in its own words what the request needs, repeats the closest line of the list, and says whether it fits. If it does, the model writes the input, the name and the mark, and the program writes the next token. If a program does not accept the input, it gives no answer, and the model should say that the program does not fit. The first line matters: in two training runs on the same texts the model called a program for 13.8\% of the requests that nothing could answer without it, and for 3.3\% with it. These requests are from our practice tasks, 48 small calculations that we used for every decision.

\paragraph{The training.} The rows are trained on made-up requests for programs whose results cannot be guessed, so that the model learns to repeat the program and not its own guess, and on 23 of the practice tasks. Many programs come in groups of three similar ones, an idea that \citet{liang2026tools} uses for outside tools. After every step the rows are moved to a nearby point that meets the conditions under which the certificates of Section~\ref{sec:proven} stay valid (Appendix~\ref{app:conditions}). A script removed the groups whose words came close to a rule of the first test or of the library. The rules of the second test were written later (Appendix~\ref{app:deviations}).

\paragraph{Results.} With simulated layers, \nCRowsMade\% of the requests for made-up programs that the training did not contain are answered right, and \nCRowsTasks\% on the practice tasks with all 48 programs installed. Where nothing fits, the model says so in \nCRowsNothing\% of the practice requests, but only in \nCRowsTheme\% if the list contains a program of the same theme. Appendix~\ref{app:settings} lists all settings.
\section{The model extends itself}\label{sec:extension}

\subsection{From a rule in words to a program in the weights}\label{sec:learning}

\paragraph{What the model is given.} The public model gets one page of instructions (Appendix~\ref{app:page}), the new rule in plain words, the form of the input and of the answer, and three worked examples. It writes two ordinary Python functions: one gives the answer to an input, the other draws a random input and so shows which inputs can occur. The model never sees a reference function or further examples. It is told only when a function fails, when an answer is not allowed, and when a worked example comes out wrong.

\paragraph{From a function to a table.} The compiler takes tables and not Python. A script runs the function on many inputs and tries three kinds of table: a state machine that reads the input once from left to right and has at most 15 states and one more for inputs that do not fit, found in the manner of automata learning \citep{angluin1987learning}; a list of all inputs, if at most 250 can occur; and a table over a few sums. For the last kind the script watches the function at work and notes the whole numbers that it compares or divides. It keeps those that are sums of one contribution for every character, for example the minutes between two times of day. The finished table must agree with the function on 60,000 random inputs, on inputs just before and after a change of the answer, and on every combination of the sums that can occur.

\paragraph{Which program is taken.} Three examples do not single out a rule, and a wrong program would be installed and proven just like a right one. So the model writes in six separate conversations, with up to four attempts in each. Functions that agree on the inputs that any of them drew form a group. Where two groups differ, the model works out one such input by hand, three times. The majority becomes a further worked example, and functions that give something else go back to the model. A group wins if no other is left and at least two of its members were written with the model's hidden reasoning, its \emph{thinking}, switched on. The table is kept only if a function from a second conversation agrees with it. If not, the rule is not learned.

\paragraph{Two versions, and the size of the model.} In the first version, developed on the practice tasks and used in the first test, the model had to declare the form of the input, and the script had only the first two kinds of table. The second, described above, was developed on the rules of the first test. Smaller models write far fewer right programs, larger ones hardly more (Appendix~\ref{app:size}).

\subsection{Two tests and a library}

\paragraph{The two tests.} Two separate AI agents, who were told nothing about programs in weights, wrote 50 everyday rules each, every rule with a reference function, three examples and six ways to ask, three of which avoid the words of its title. They were told the form that our programs need: an input of 1 to 15 characters that stands in the request as it is, and an answer from a fixed list of single tokens. About half of the rules can be looked up, such as the check digit of a bank account number; the others are private, such as the points in a family dice game. In both tests a further separate agent answered ten inputs for every rule from its text alone, and all 1,000 answers agreed with the reference. The first test showed a fault in our software. We repaired the learning step with its rules as development data, wrote down a second plan, and only then gave the model the rules of the second test. There is no third test.

\paragraph{A whole library.} The Python library python-stdnum \citep{dejong2026stdnum} knows the check characters of numbers from many countries, characters that are computed from the others so that typing errors show. We took all 113 modules that compute one themselves. In 98 of them at least one check character has an input of at most 15 characters and an answer of one, which gives 132 rules. We left none of these out, and the library itself is the reference. It was learned with the first version.

\paragraph{Order and measures.} A script draws the order of the rules and the names of the programs, so that we could not choose them. After 1, 5, 10, 20, 30, 40 and 50 rules, learned or not, the model gets 24 new requests for every program installed so far. It also gets requests with up to 50 inputs, requests that need two programs, requests that no installed program fits, and \nCQuestions{} general questions with the list of programs in front. A program counts as right if it agrees with the reference on 5,000 randomly drawn inputs. Two plans name the measures and targets; Appendix~\ref{app:measures} has the numbers and Appendix~\ref{app:deviations} our departures from the plans. All numbers of this section for programs in the weights come from the real model files.

\subsection{Results}\label{sec:results}
\paragraph{Programs learned.} The first test missed its target for learning. The second met an easier one, for the rules that our software can store. The first target was a right program for 80\% of the everyday rules and at most one wrong program. In the first test programs were installed for \nCOneInstalled{} of 50 rules, and \nCOneRight{} were right. The other two gave no answer for some inputs, and we count them as wrong. The fault was mostly ours. On 1,000 new inputs for every rule, before any table was made, the model's Python functions were right for all 50 rules in at least one of the six conversations, and for 48 in at least two. But the model often declared the form of the input wrongly, as our instructions were awkward there, and our script could store only rules that need little memory.

In the second test programs were installed for \nCThreeInstalled{} of 50 rules, and \nCThreeRight{} are right. The second plan counts only the rules that our software can store at all; a separate AI agent found with the frozen script that these are \nCThreeStorable. For \nCThreeStorableRight{} of them, or \nCThreeStorableShare\%, the model installed a right program, so the target of 80\% and at most one wrong program is met. Of all 50 rules this is \nCThreeRightShare\%. The wrong one is about whose turn it is to wash up: two of the model's functions were right, but when it worked out a disputed input by hand, it was wrong three times out of three and so overruled them. In a variant that may ask the person (here the reference function) about two such inputs for each rule, all \nCThreeAskInstalled{} installed programs were right. For the library \nCTwoInstalled{} programs were installed for 132 rules, \nCTwoRight{} of them right.

\begin{figure}[t]\centering
\includegraphics{figures/fig4_results.pdf}
\caption{Left: new requests answered right, against the number of programs installed by then. The dashed line is the public model trained on its own worked answers for the rules of the first test. Right: requests with several inputs in the second test, by our file and by the public model with all rules in its prompt.}\label{fig:results}
\end{figure}

\paragraph{New requests.} The model often names a wrong line of the list or refuses the right one, most often when a request uses other words. With all programs of a test installed, it answers \nCOneRequests\% of new requests right in the first test, \nCThreeRequests\% in the second and \nCTwoRequests\% for the library (Figure~\ref{fig:results}, left). The target was 90\% for the rules with a right program. Only the first test reaches it, with \nCOneRequestsGood\%; the second has \nCThreeRequestsGood\% and the library \nCTwoRequestsGood\%. Most errors lie in the choice of the program. The others, \nCThreeSlipShare\% of the errors in the second test, are errors in copying the input into the call. When a request uses the words of the title, the model answers \nCThreeTitleWords\% right in the second test; when it uses other words, \nCThreeOtherWords\%. For the library it names a wrong line of the list for \nCTwoLineWrong\% of the requests and refuses the right one for \nCTwoLineRejected\%. The words matter: requests with the word ``check'', as in the list, are answered right in \nCTwoCheckWord\%, the others, such as ``What is its ninth digit?'', in \nCTwoNoCheckWord\%.

\paragraph{Choosing in a separate step.} A step of its own for the choice gives more right answers, in the second test only if the model thinks there. The public model reads the list and the request, thinks for at most 1,024 tokens and names one line, and our file answers with only this line in its list and with the words ``It fits.'' already written. In the second test this gives \nCThreeTurnsLong\% right answers, at \nCThreeTurnsLongTokens{} tokens each instead of \nCThreeTokens, but only \nCThreeTurnsShort\% without thinking. For the library, where we tried it after we knew the first result, it gives \nCTwoTurnsLong\% with and \nCTwoTurnsShort\% without thinking, instead of \nCTwoRequests\%. But where nothing fits, it names a similar program more often: for the library the share of such requests with a call rises from \nCTwoFalseCalls\% to \nCTwoTurnsShortFalse\% without and \nCTwoTurnsLongFalse\% with thinking.

\paragraph{Requests that no program fits.} The model seldom calls a program when none fits, but in the first test and for the library more often than the target allows. The plan measures this with the rules that come later in the order. There the model writes a call in \nCOneFalseCalls\%, \nCThreeFalseCalls\% and \nCTwoFalseCalls\% of the requests, in the order of Table~\ref{tab:main}, which also has the rules without a program; the target was 2\%. It gives an answer, and does not say that nothing fits, in \nCOneWrongResult\%, \nCThreeWrongResult\% and \nCTwoWrongResult\%, in the two tests nearly always one that it makes up after a call without an answer. Among \nCQuestions{} general questions with the list in front there was no call at all, and \nCThreeGeneralList\% were answered right in the second test (\nCPublicGeneral\% by the public model without a list).

\paragraph{Calls without an answer.} When a called program gives no answer, the file as tested often makes one up, and the file that we corrected later hardly ever does with one input. A program gives no answer to an input of another form (Appendix~\ref{app:library-rules} has an exception), and the model should then say that the program does not fit. Here we made a mistake: in the training the mark had another embedding than in the real files. An answer overwrites this embedding, but a call without an answer leaves it, and the model has not learned to read it. In the second test this happened in \nCThreeSilentAnswers{} requests with one input, and in \nCThreeSilentMadeUp{} of them the model made up an answer. After the tests we trained the rows for one more pass with the right embedding, on made-up programs as before; no rule of the tests was used to train or to choose them, and the theorem holds for them too. The corrected file makes up an answer in \nRThreeSilentMadeUp{} of \nRThreeSilentAnswers{} such cases. But it fails in nearly all requests for three rules of the second test, for two of them because it writes a hyphen and a letter as one token, and in requests with several inputs it still overlooks calls without an answer.

\paragraph{More skills, more inputs.} More programs cost little in the two tests and more in the library, and the programs help most when a request has many inputs. When all programs were there, requests for the first ten rules were right at most three points less often than before in the two tests, which was the target, though only \nCOneTenKinds{} and \nCThreeTenKinds{} of these rules have a program there, and the 95\% intervals reach down to a loss of \nCOneTenLow{} and \nCThreeTenLow{} points. For the library they were right \nCTwoTenLoss{} points less often, and with the corrected rows \nRTwoTenLoss{} points, from \nRTwoTenAlone\% to \nRTwoTenEnd\%. Requests with 50 inputs are right for every input more often than with all rules in the prompt and a long thought (Figure~\ref{fig:results}, right), as planned, though in the first test only by 20 to 15 of 30. When some check digits in such a request are wrong and the model has to say which, it gets all 50 right only in \nCTwoWrongListsFifty\% of the cases for the library. Requests that need two programs are right in \nCOnePairs\%, \nCThreePairs\% and \nCTwoPairs\%.

\paragraph{What stays the same.} No compared bit differs. We compared the real files bit by bit in the setting of the theorem, in both tests and for the library: the public model with the files that hold all programs and none, on texts without the new tokens and without the logits of these tokens; the files with ten and with all programs, on texts that call only the first ten; and the files with no and with all programs, on texts without a call. Of \nCAllLogits{} billion logits none differs. All \nCAllCalls{} calls that a program answers were followed by exactly its answer. For the file of the first test, with either set of rows, Lean proves for every text of the domain that a program's answer, if it gives one, gets the strictly largest logit, and that removing the last program changes no text that does not call it (Section~\ref{sec:proven}). For the files of the second test and of the library, Lean's compiled evaluation decided that they meet the general theorem's conditions on a file (Appendix~\ref{app:compiler}); Lean states no instance for them. Without a list the new tokens are masked, and our files then chose the public model's token at all \nCMarkWritten{} positions of their answers to the general questions.

\subsection{Compared with other methods}\label{sec:results-other}
\emph{The rules in the prompt.} With all rules in its prompt and a long thought, the public model is as accurate on requests with one input in the first test and more accurate in the others (Table~\ref{tab:main}); with only the right rule there it has \nCOneRuleLongInstalled\%, \nCThreeRuleLongInstalled\% and \nCTwoRuleLongInstalled\%. It also answers requests for rules without a program: over all rules it is right in \nCOneRulesLong\%, \nCThreeRulesLong\% and \nCTwoRulesLong\%, our file in \nCOneAllRules\%, \nCThreeAllRules\% and \nCTwoAllRules\%. Without the thought it falls to \nCOneRulesShortInstalled\%, \nCThreeRulesShortInstalled\% and \nCTwoRulesShortInstalled\% on rules with a program.

\emph{Training on its own answers.} The public model is trained on at most 120 answers for every rule of the first test, worked out with the rule in its prompt, and on its own answers to ordinary prompts, which should hold the rest. Then it answers \nCOneTrained\% of the requests for all 50 rules right (our file \nCOneAllRules\%), and \nCOneTrainedInstalled\% of those for the 15 rules with a program (our file \nCOneRequests\%). But the training changes the model everywhere. On texts that have nothing to do with the rules, \nCElseTrainedLogits\% of the logits are not those of the public model, and at \nCElseTrainedToken\% of the positions it would choose another token (Table~\ref{tab:elsewhere}, from a repetition of the training). It answers \nCElseTrainedRight\% of the general questions right, the public model \nCElsePublicRight\%, but \nCElseTrainedChanged{} of the \nCQuestions{} answers are not the same. On the same texts our files change none of these logits, tokens or answers.

\emph{The same programs outside the model.} If the program's answer is inserted as an ordinary token, \nCOneOutside\%, \nCThreeOutside\% and \nCTwoOutside\% are right; but the rows were trained with programs inside.

\emph{Low-rank additions to all layers (LoRA) instead of trained rows} \citep{hu2021lora}. With one input this version answers \nCOneLowRank\%, \nCThreeLowRank\% and \nCTwoLowRank\% of the requests right (its target was 95\%), with 50 inputs more than our file, \nCOneLowRankListsFifty\%, \nCThreeLowRankListsFifty\% and \nCTwoLowRankListsFifty\%, and it calls less often when nothing fits. But it changes the public model as much as the training above does (Table~\ref{tab:elsewhere}), and the theorem would compare a file only with this trained one.
\section{Limits}\label{sec:limits}

\paragraph{The choice is learned, and it is the weak point.} No theorem says that the model picks the right line of the list, and when a request uses other words, it often does not (Section~\ref{sec:results}).

\paragraph{The proof is about the table, not about what the person meant.} If the installed table has an answer for a call, that answer is the model's first choice. That the table equals the model's function is tested on many inputs, not proven. When the model settles a dispute between its functions, it can misread the rule, as it did for the one wrong program of the second test, and a wrong program is installed and proven like a right one.

\paragraph{A limited class of skills.} An input has at most \nAOperandPlaces{} characters, an answer is one token, and the rule must fit into a small table: even with programs written by hand the compiler cannot hold \nAStreamOneNo{} of the \nAStreamOneRules{} rules of the first test, and for 16 of the second our software found no table. On requests with one input the public model with all rules in its prompt and a long thought is as accurate or better, and an outside tool would save the same tokens.

\paragraph{The theorem has conditions.} It covers texts of at most \nATmax{} tokens with at least \nAFirstMark{} before the first mark, computed one at a time, on machines whose arithmetic follows a list of rules. These are tested, not proven: at all matrix sizes of Qwen3-4B no test on L4 and A100 cards broke one (Appendix~\ref{app:trust}). One of them fails with PyTorch's default setting, which must be changed to forbid reduced-precision reductions inside bfloat16 matrix products. Without a list the new tokens must be masked: otherwise the mark would be chosen at \nCMarkPlainWins{} of \nCMarkPlain{} positions of plain texts. Our answers were computed with faster attention and in batches of 16 or 48, outside these conditions; with faster attention and up to eight texts at a time no bit differed either (Appendix~\ref{app:measures}).

\paragraph{The evidence is small.} The first test missed its main target, and the second used a procedure that we had repaired on the rules of the first. Both tests and the library used one model. Separate AI agents, not people, wrote and checked the everyday rules. They wrote them for the form of our programs, so every rule has it, and the first writer saw titles of our to-do list (Appendix~\ref{app:deviations}).

\paragraph{Misuse.} An added layer can also carry a harmful rule \citep{fleshman2026malicious}. Ours can be seen, because the file has more layers. A file of unknown origin should be compared with the public one before use.
\section{Related work}\label{sec:related}

\paragraph{Models that change their own weights.} One of the five studies named in Section~\ref{sec:introduction} says what tests on sample problems leave open: ``Doing better on practice questions does not guarantee a better model'' \citep{ling2026selfwsp}. Where a model writes its own training texts, its accuracy on earlier tasks falls as changes are added \citep{zweiger2025seal}, and a survey calls it an open question when a requirement that holds for each single change also holds for many together \citep{pu2026trustworthy}. A language model has written the weights of small separate networks, which verification software then checked \citep{gross2026policies}. We found no earlier work in which a model extends its own weights and a proof covers its output on all texts of a domain that do not call the new skill.

\paragraph{Programs in the weights.} Tracr and ALTA compile programs into new transformers \citep{lindner2023tracr,shaw2024alta}. Others have put arithmetic \citep{sah2026cpu}, a game \citep{marosi2026programs}, a processor \citep{agrawal2026qwenputer}, a story writer \citep{chawla2026lm2} and an attack \citep{fleshman2026malicious} into public language models, the last three as new layers in front of the model's own, as we do. There tests show that the other outputs change little. Two models stay the same bit for bit while a gate keeps an added part closed: that of \citet{granitzer2026tape}, whose learned gate stayed closed on all 3,800 texts of their test, and that of \citet{tonmoy2026gated}, whose code never runs the added part for other kinds of input, which proves the sameness at once (under the same kernels and batches). Our added layers run on every text, and the proof is about their arithmetic.

\paragraph{Proofs about a change.} Our earlier paper proves that a single added skill which passes a finite check changes no other output of a public model \citep{tomar2026skills}. This paper proves one theorem for all well-formed programs that the compiler accepts, as a verified compiler such as CompCert does \citep{leroy2009compiler}. For small networks there are proofs that a repair leaves the outputs away from the repaired region as they were \citep{fu2021sound}, and that an edit removes one skill and keeps another on a region of inputs \citep{uddin2026certified}. A model trained to calculate is proven to be exact at any length once it passes a finite test \citep{mohsenvand2026sketchpad}. For language models, one editing method keeps the output of the edited layer on stored facts, proven in exact arithmetic \citep{fang2025alphaedit}, and other work bounds the change on sampled texts \citep{andric2025blockcert,usama2026envelopes}.

\paragraph{Separate parts and outside tools.} A network forgets no old task if every task has its own part and somebody names the task \citep{rusu2016progressive,mallya2017packnet}. Here the text itself selects the program. Models also write tools for themselves as code that stays outside \citep{cai2024toolmakers,wang2023voyager}.
\section{Conclusion}\label{sec:conclusion}

A language model can change its own weights under a proof, if the change is of a kind that a compiler can make. Here the model writes the program, the compiler writes the weights, and one theorem says that, within the limits of Section~\ref{sec:limits}, every text that does not call the new skill keeps its output, down to the last bit. Today this serves small, exact skills, such as check digits, codes and house rules. They need a few dozen tokens for an answer, and on requests with many inputs they are right more often than the model's own long thought. The weak part is the model's choice among its programs. Four things would widen the method: more kinds of programs, answers of several tokens, a better choice of the program, and a proof for longer texts.
\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.
\bibliographystyle{plainnat}
\bibliography{refs}

@misc{agrawal2026qwenputer,
  author = {Agrawal, Divyansh},
  title = {{Qwenputer}: a computer compiled into the weights of a pretrained language model},
  howpublished = {Software, version 0.1.0, \url{https://github.com/divagr18/qwenputer}},
  year = {2026}
}

@article{andric2025blockcert,
  author = {Andric, Sandro},
  title = {{BlockCert}: Certified Blockwise Extraction of Transformer Mechanisms},
  journal = {arXiv:2511.17645},
  year = {2025}
}

@article{angluin1987learning,
  author = {Angluin, Dana},
  title = {Learning Regular Sets from Queries and Counterexamples},
  journal = {Information and Computation},
  volume = {75},
  number = {2},
  pages = {87--106},
  year = {1987},
  doi = {10.1016/0890-5401(87)90052-6}
}

@inproceedings{cai2024toolmakers,
  author = {Cai, Tianle and Wang, Xuezhi and Ma, Tengyu and Chen, Xinyun and Zhou, Denny},
  title = {Large Language Models as Tool Makers},
  booktitle = {International Conference on Learning Representations},
  year = {2024},
  note = {arXiv:2305.17126}
}

@article{chawla2026lm2,
  author = {Chawla, Naman and Dhiman, Chhavi},
  title = {{LM2} Compiling a Language Model into Another Model Weights},
  journal = {arXiv:2611.29577},
  year = {2026}
}

@misc{dejong2026stdnum,
  author = {{de Jong}, Arthur},
  title = {{python-stdnum}: {Python} module to handle standardized numbers and codes},
  howpublished = {Software, version 2.2, \url{https://arthurdejong.org/python-stdnum/}},
  year = {2026}
}

@article{fan2026embodied,
  author = {Fan, Jiajun and He, Neil and Zheng, Qinglong and Yang, Changyi and Wei, Tong and Mao, Andy and Li, Zetian and Cheng, Chaoran and Ren, Hui and Guo, Ruihan and Zhong, Xianrui and Yu, Xizheng and Li, Jingyuan and Zhu, Xi and Liang, Kaiqu and Xu, Chang and Qian, Zun and Xiong, Zidi and Zhao, Yuezhu and Huang, Xu and Liu, Ge},
  title = {Self-Upgrading Embodied Agents},
  journal = {arXiv:2611.31117},
  year = {2026}
}

@article{fan2026rewrite,
  author = {Fan, Jiajun and He, Neil and Yang, Changyi and Mao, Andy and Zhu, Xi and Cheng, Chaoran and Liang, Kaiqu and Shen, Shuaike and Li, Zetian and Guo, Ruihan and Liu, Ge},
  title = {Language Models Can Rewrite Their Own Weights},
  journal = {arXiv:2611.21885},
  year = {2026}
}

@inproceedings{fang2025alphaedit,
  author = {Fang, Junfeng and Jiang, Houcheng and Wang, Kun and Ma, Yunshan and Jie, Shi and Wang, Xiang and He, Xiangnan and Chua, Tat-Seng},
  title = {{AlphaEdit}: Null-Space Constrained Knowledge Editing for Language Models},
  booktitle = {International Conference on Learning Representations},
  year = {2025},
  note = {arXiv:2410.02355}
}

@article{fleshman2026malicious,
  author = {Fleshman, William and Lucas, Joseph},
  title = {Malicious Thoughts: Compiling Malware into Language Models without Training},
  journal = {arXiv:2612.26854},
  year = {2026}
}

@article{fu2021sound,
  author = {Fu, Feisi and Li, Wenchao},
  title = {Sound and Complete Neural Network Repair with Minimality and Locality Guarantees},
  journal = {arXiv:2110.07682},
  year = {2021}
}

@article{granitzer2026tape,
  author = {Granitzer, Michael and Zerhoudi, Saber and Al-Maamari, Mohammad and Dang, Hai Dang and {Ghosh Dastidar}, Kanishka},
  title = {A Tool in the Forward Pass: Frozen Tape Modules as Layers of a Small Language Model},
  journal = {arXiv:2611.00783},
  year = {2026}
}

@article{gross2026policies,
  title={Weight-space programming of policies and their verification via model checking},
  author={Gross, Dennis},
  journal={arXiv:2611.11604},
  year={2026}
}

@article{hao2023toolkengpt,
  author = {Hao, Shibo and Liu, Tianyang and Wang, Zhen and Hu, Zhiting},
  title = {{ToolkenGPT}: Augmenting Frozen Language Models with Massive Tools via Tool Embeddings},
  journal = {arXiv:2305.11554},
  year = {2023}
}

@article{hu2021lora,
  author = {Hu, Edward J. and Shen, Yelong and Wallis, Phillip and Allen-Zhu, Zeyuan and Li, Yuanzhi and Wang, Shean and Wang, Lu and Chen, Weizhu},
  title = {{LoRA}: Low-Rank Adaptation of Large Language Models},
  journal = {arXiv:2106.09685},
  year = {2021}
}

@article{leroy2009compiler,
  author = {Leroy, Xavier},
  title = {Formal Verification of a Realistic Compiler},
  journal = {Communications of the ACM},
  volume = {52},
  number = {7},
  pages = {107--115},
  year = {2009},
  doi = {10.1145/1538788.1538814}
}

@inproceedings{lester2021power,
  author = {Lester, Brian and Al-Rfou, Rami and Constant, Noah},
  title = {The Power of Scale for Parameter-Efficient Prompt Tuning},
  booktitle = {Proceedings of the 2021 Conference on Empirical Methods in Natural Language Processing},
  year = {2021},
  note = {arXiv:2104.08691}
}

@article{liang2026tools,
  author = {Liang, Kaisheng},
  title = {Tools Inside-Out: Improving Post-Training of Large Language Models for Function Calling},
  journal = {arXiv:2612.35696},
  year = {2026}
}

@article{lindner2023tracr,
  author = {Lindner, David and Kram{\'a}r, J{\'a}nos and Farquhar, Sebastian and Rahtz, Matthew and McGrath, Thomas and Mikulik, Vladimir},
  title = {{Tracr}: Compiled Transformers as a Laboratory for Interpretability},
  journal = {arXiv:2301.05062},
  year = {2023}
}

@article{ling2026selfwsp,
  author = {Ling, Guoming and Zhong, Shanshan and Zhang, Kaixuan and Huang, Zhongzhan},
  title = {{Self-WSP}: Can Language Models Improve Themselves Through Weight-Space Programming?},
  journal = {arXiv:2611.28833},
  year = {2026}
}

@article{mallya2017packnet,
  author = {Mallya, Arun and Lazebnik, Svetlana},
  title = {{PackNet}: Adding Multiple Tasks to a Single Network by Iterative Pruning},
  journal = {arXiv:1711.05769},
  year = {2017}
}

@article{marosi2026programs,
  author = {Marosi, Mark},
  title = {Compiling Deterministic and Continuous Programs into Pretrained Transformer Weights},
  journal = {arXiv:2612.04520},
  year = {2026}
}

@article{mohsenvand2026sketchpad,
  title={Sketchpad: certified exact arithmetic with a small vision-language model},
  author={Mohsenvand, Mostafa},
  journal={arXiv:2611.04434},
  year={2026}
}

@inproceedings{moura2021lean,
  author = {de Moura, Leonardo and Ullrich, Sebastian},
  title = {The {Lean} 4 Theorem Prover and Programming Language},
  booktitle = {Automated Deduction -- CADE 28, Lecture Notes in Computer Science},
  pages = {625--635},
  year = {2021},
  doi = {10.1007/978-3-030-79876-5_37}
}

@article{pu2026trustworthy,
  author = {Pu, Jiayue and Gao, Ang and Bai, Jinyi and Wang, Qipeng and Wen, Tongyu and Zhao, Jiahao and Qu, Keyu and Zhang, Junhao and Shen, Chenglei and Sun, Zhongxiang and Xu, Jun and Zhang, Xiao},
  title = {Trustworthy Recursive Self-Improvement in the Era of Large Models: Foundation, Risks, Evaluation and Open Challenges},
  journal = {arXiv:2610.35193},
  year = {2026}
}

@article{rusu2016progressive,
  author = {Rusu, Andrei A. and Rabinowitz, Neil C. and Desjardins, Guillaume and Soyer, Hubert and Kirkpatrick, James and Kavukcuoglu, Koray and Pascanu, Razvan and Hadsell, Raia},
  title = {Progressive Neural Networks},
  journal = {arXiv:1606.04671},
  year = {2016}
}

@article{sah2026cpu,
  author = {Sah, Tanmay},
  title = {A {CPU} Inside an {LLM}: Zero-Gradient Compilation of Exact Circuits into Pretrained Weights},
  journal = {arXiv:2611.26450},
  year = {2026}
}

@article{schmidhuber2003goedel,
  author = {Schmidhuber, J{\"u}rgen},
  title = {{G{\"o}del} Machines: Self-Referential Universal Problem Solvers Making Provably Optimal Self-Improvements},
  journal = {arXiv:cs/0309048},
  year = {2003}
}

@article{shaw2024alta,
  author = {Shaw, Peter and Cohan, James and Eisenstein, Jacob and Lee, Kenton and Berant, Jonathan and Toutanova, Kristina},
  title = {{ALTA}: Compiler-Based Analysis of Transformers},
  journal = {arXiv:2410.18077},
  year = {2024}
}

@article{sun2026agents,
  author = {Sun, Yutao and Xu, Yue and Chen, Mingshuai and Zhao, Tiancheng},
  title = {When Agents Can Rewrite Model Weights},
  journal = {arXiv:2612.44245},
  year = {2026}
}

@misc{tomar2026release,
  title={A language model that adds skills to its own weights: proofs, programs, tests and raw answers},
  author={Tomar, Tejasvi Singh},
  howpublished={Data set, Zenodo},
  year={2026},
  note={\href{https://doi.org/10.5281/zenodo.25834537}{doi: 10.5281/zenodo.25834537}}
}

@misc{tomar2026skills,
  author = {Tomar, Tejasvi Singh},
  title = {Adding skills to a language model with proof that nothing else changes},
  year = {2026},
  howpublished = {Zenodo, version 3},
  doi = {10.5281/zenodo.25837686},
  url = {https://doi.org/10.5281/zenodo.25837686}
}

@article{tonmoy2026gated,
  title={Modality-Gated Deep Adapters: Adding a Modality to a Frozen Embedding Model with Exact Preservation},
  author={Tonmoy, Abdul Basit and Hoque, Kazi Fardinul and Arham, Md. Shahrier Islam and Luthra, Arman},
  journal={arXiv:2609.26182},
  year={2026}
}

@article{uddin2026certified,
  author = {Uddin, Md Sazid and Mazumder, Md. Khairul Alam and Mridha, M. F.},
  title = {Certified Mechanistic Edits: Behavioral Guarantees for Skill Removal and Preservation},
  journal = {arXiv:2610.03502},
  year = {2026}
}

@article{usama2026envelopes,
  author = {Usama, Muhammad and Qadir, Muhammad Saad},
  title = {Where Did the Update Go? {Certifying} Declared Change Envelopes for Model Updates},
  journal = {arXiv:2611.04192},
  year = {2026}
}

@article{wang2023voyager,
  author = {Wang, Guanzhi and Xie, Yuqi and Jiang, Yunfan and Mandlekar, Ajay and Xiao, Chaowei and Zhu, Yuke and Fan, Linxi and Anandkumar, Anima},
  title = {{Voyager}: An Open-Ended Embodied Agent with Large Language Models},
  journal = {arXiv:2305.16291},
  year = {2023}
}

@article{wu2026rsi,
  author = {Wu, Shenxi and Ji, Zihe and Wu, Xuansheng and Lu, Yaojie and Gui, Tao and Lin, Dahua and Zhang, Qi and Jiang, Yugang and Zhou, Bowen and Wang, Zhecan},
  title = {{$R^3$} = {RSI} Freedom? {One} Model, Three Roles, and the Ability to Improve the Improver},
  journal = {arXiv:2612.35479},
  year = {2026}
}

@article{yang2025qwen3,
  author = {Yang, An and Li, Anfeng and Yang, Baosong and Zhang, Beichen and Hui, Binyuan and Zheng, Bo and Yu, Bowen and Gao, Chang and Huang, Chengen and Lv, Chenxu and others},
  title = {{Qwen3} Technical Report},
  journal = {arXiv:2505.09388},
  year = {2025}
}

@inproceedings{zhang2025darwin,
  author = {Zhang, Jenny and Hu, Shengran and Lu, Cong and Lange, Robert and Clune, Jeff},
  title = {{Darwin G{\"o}del Machine}: Open-Ended Evolution of Self-Improving Agents},
  booktitle = {International Conference on Learning Representations},
  year = {2026},
  note = {arXiv:2505.22954}
}

@article{zhang2026selfwrite,
  author = {Zhang, Linghua and Li, Yunhe},
  title = {Recursive Self-Editing: {LLMs} Program Their Own Weight Edits for Self-Improvement},
  journal = {arXiv:2611.29513},
  year = {2026}
}

@article{zweiger2025seal,
  author = {Zweiger, Adam and Pari, Jyothish and Guo, Han and Aky{\"u}rek, Ekin and Kim, Yoon and Agrawal, Pulkit},
  title = {Self-Adapting Language Models},
  journal = {arXiv:2506.10943},
  year = {2025}
}
\appendix
\renewcommand{\topfraction}{0.9}\renewcommand{\bottomfraction}{0.6}\renewcommand{\textfraction}{0.06}\renewcommand{\floatpagefraction}{0.75}\setcounter{topnumber}{4}\setcounter{bottomnumber}{3}\setcounter{totalnumber}{6}
\section{The statements}
\label{app:statements}

The theorems are stated in Lean in the file \texttt{VC/Statement.lean} of the material (sha256 beginning \texttt{\nAStmtSha}). Those
that are proved now stand there only as a pointer: their statements, word for word, stand with their proofs in \texttt{VC/Final.lean}
(sha256 beginning \texttt{\nAFinalSha}), and Table~\ref{tab:statements} gives the file and line where each theorem stands. Each statement is about the earlier paper's semantics of the network on bfloat16 bit patterns,
unchanged: any machine whose operations meet the arithmetic contract, the network's logits computed by it, the table certificate, the
block condition and the certified form of an answer. Table~\ref{tab:statements} lists every theorem with its line and what it says;
the assumptions of the \nAThmAssumptions{} theorems about the network are the structure \texttt{Assumptions}
(line~\nALineAssumptions{}), which the box of Section~\ref{sec:proven} gives in plain words; \texttt{install\_step}, \texttt{removal\_last}
and \texttt{removal\_last\_fixed} are facts about the compiler alone and assume nothing about the machine or the model.

All \nATheoremCount{}
theorems are{} proved; for each, Lean prints only the three standard axioms of its logic (\texttt{propext}, \texttt{Classical.choice},
\texttt{Quot.sound}). 

The statement moved during the proofs; Appendix~\ref{app:deviations} lists every change with its reason.

\paragraph{The assumptions in detail.} The box of Section~\ref{sec:proven} in full. The machine: the second contract of the earlier
paper holds at the shapes of the file's matrices, the output head's included (the last step of an answer certificate, the logits, is a product with the head's
matrix), for texts of up to \nATmax{} tokens (additions and multiplications round to nearest,
sums of up to 24 significant bits are exact, the norm and the attention keep stated error bounds); a model that generates token by token
with a cache of keys and values is covered when every step meets the contract, so the tests must run in that mode too; at each of
these shapes and for every input, identical rows of a weight matrix give identical outputs (the proof uses this only for the reading
layer's keys, on the embeddings of the ordinary tokens and of the mark); and, for the changed file only, at each of these shapes an
output entry of a matrix product depends only on its own weight row (the corollary uses this at the output head). These two
properties and the contract are tested at every Qwen3-4B shape (Appendix~\ref{app:trust}). The base model: the table certificate (one direction on which every
ordinary token's embedding lies far on the negative side, with a margin); a certificate for each certified answer (on Qwen3-4B, each of the \nAAnswerTokens{}
answer tokens) that its answer vector, written at the mark into any hidden state whose other entries are bounded, gives its token the
strictly largest logit, all logits finite, after all of the base model's layers; the reading layer passes the block check and, on every text of the domain, leaves at each mark
exactly the codes of the tokens at the \nAPlaces{} places before it (a code for each token that has a recogniser at its place) and small
values in its copy columns; and the facts of the interface, each decided once: the mark is not an ordinary token, its embedding holds 1
at the \nAAnchors{} anchor columns and $+0$ elsewhere, the width is the number of anchors times a power of 4, so that the anchors keep
exact values through the norm, the copy columns are small enough not to disturb the norm, and the entries of the table certificate's
direction have at most \nAVetoBits{} significant bits and add up to at most $2^{\nAVetoSumExp}$. The file: every program is well formed (sizes, value ranges, at every
place distinct classes, exactly one of them `any other token', certified answers, the budgets that keep every sum exact), the programs' names are distinct, the file's added units are exactly what the compiler
makes of its programs, every writer
stands in the last gate layer, and no two programs share a unit; when a program is installed, only that program and its units are
checked.

\begin{table}[tp]
\centering\small
\begin{tabular}{@{}l l r p{8.4cm}@{}}
\toprule
theorem & file & line & what it says \\
\midrule
\texttt{main} & \nAInMain{} & \nALineMain{} & For any two valid files with the same base model, the same reading layer and the same certified answers, and every text of
  the domain:
  if the text calls the same set of programs in both files, the two files give the same logits, bit for bit, at every position. \\
\texttt{correct} & \nAInCorrect{} & \nALineCorrect{} & At every mark at which the text calls a program of a valid file: if the program answers, the answer
  is among the certified answers and its token has the strictly largest logit there, all logits finite; if it gives no answer, every
  entry of the hidden state that the base model's first layer receives at the mark is finite and at most 1 in size. \\
\texttt{uncalled} & \nAInUncalled{} & \nALineUncalled{} & At a mark whose preceding token names no program of the file, the same bound: nothing is
  written. \\
\texttt{silence} & \nAInSilence{} & \nALineSilence{} & On every text without the mark (every token ordinary, at most \nATmax{} tokens), a valid file
  gives the base model's logits, bit for bit, at every position. \\
\texttt{no\_call} & \nAInNoCall{} & \nALineNoCall{} & On every text of the domain that calls no program of a valid file, the file gives the logits of
  the file without programs (the base model with the reading layer and the mark's embedding). \\
\texttt{later\_installations} & \nAInLater{} & \nALineLater{} & The files the compiler makes of the programs $P_1,\dots,P_k$ and of $P_1,\dots,P_j$,
  each at its least depth, give the same logits, bit for bit, at every position, on every text of the domain that calls none of $P_{j+1},\dots,P_k$. \\
\texttt{removal\_any} & \nAInRemovalAny{} & \nALineRemovalAny{} & Zeroing the units of any program of a valid file gives a valid file; and two valid files,
  the second holding some of the first's programs, agree on every text of the domain that calls none of the missing ones. \\
\texttt{install\_step} & \nAInInstall{} & \nALineInstall{} & A valid file and the check of one new program and its units give a valid file: an
  installation needs the check of the new program only. \\
\texttt{removal\_last} & \nAInRemovalLast{} & \nALineRemovalLast{} & If a program needs no further layer, zeroing its units after its installation gives
  back the previous file exactly. \\
\texttt{removal\_last\_fixed} & \nAInRemovalFixed{} & \nALineRemovalFixed{} & In a file of fixed depth (its number of added layers chosen when it is
  made), the same holds at every installation, and a refused program leaves the file unchanged. \\
\texttt{silence\_public} & \nAInSilencePublic{} & \nALineSilencePublic{} & On every text without the new tokens (the mark and the trained rows), every logit of
  every token that is not new has the base model's own bits at every position, if the machine's matrix product is row-local at every shape of
  the network's matrices, the output head's included; the new tokens' own logits are not covered. \\
\bottomrule
\end{tabular}
\caption{The theorems of the general statement, with the file (in \texttt{VC/}) and line where each stands. The definitions, all in
\texttt{VC/Statement.lean}: the domain of texts is defined by
\texttt{MarkText} (line~\nALineMarkText{}: at most \nATmax{} tokens, every token other than the mark ordinary) and the domain of the
reading certificate, for this paper's reading \texttt{StartsLate} (line~\nALineStartsLate{}: at least \nAFirstMark{} tokens before the
first mark); a text calls a program when the program's name stands
just before some mark (\texttt{Calls}, line~\nALineCalls{}). The certificate of the reading layer is \texttt{ReadOK}
(line~\nALineReadOK{}), that of an answer \texttt{AnsCert} (line~\nALineAnsCert{}), and the bound on the entries of the table
certificate's direction \texttt{VetoBits} (line~\nALineVetoBits{}).}
\label{tab:statements}
\end{table}

The instances on the real base model are in the namespaces \texttt{VC.InstS85H} (the file with \nASEightyFiveBuilt{} programs; module \texttt{R1.S85Final}) and
\texttt{VC.InstF25H} (the file with \nAFourBPrograms{} programs; module \texttt{VC.InstF25Final}). \texttt{correct\_S85} and \texttt{correct\_F25} state Theorem~\ref{thm:correct} for the two files at
every mark that calls one of their programs; \texttt{removal\_S85} states the agreement of the file with \nASEightyFiveBuilt{} programs with the file of its
programs but the last, and \texttt{removal\_F25} that of the file with \nAFourBPrograms{} programs with the file of its
\nAFourBProgramsSmall{} state machines, each on every text of the domain that calls none of the programs that only the larger file
holds. All four are about the network of the public model with the reading layer and the file's layers, on every text of at most
\nATmax{} tokens whose marks have at least \nAFirstMark{} tokens before them (\texttt{MarkText} and \texttt{StartsLate}; on this base
model every token but the mark is ordinary, so \texttt{MarkText} asks only for the length), and their only assumptions are the machine's: the contract and \texttt{EqRowsW} at Qwen3-4B's shapes. The
base model's assumptions are assembled from its certificates (\texttt{A4B}) and the answer certificates of each file's answers from their
survival chains (\texttt{hans4}, \texttt{hans25}), all on the standard axioms only. The validity of the files and the well-formedness
of their programs are decided by Lean's compiled evaluation (\texttt{native\_decide}): for each theorem Lean prints the three standard
axioms and one auxiliary axiom for each such fact that it uses (\texttt{valid85} and \texttt{wf85\_all}, and \texttt{valid84} for the
removal; \texttt{valid25} and \texttt{wf25\_all}, and \texttt{valid23} for the removal), each standing for trust in Lean's compiled
evaluation of that one fact. Earlier versions of these instances, with the base model's assumptions \texttt{A} as their only assumption, are
in \texttt{VC/InstS85Run.lean} and \texttt{VC/InstF25Run.lean}. On the standard axioms alone, \texttt{VC.InstS85Std.correct\_S85\_final}
and \texttt{removal\_S85\_final} state the same, with the same assumptions and scope, for the certificates' file
\texttt{VC.Pc4B.S85.F}: the programs of the file with \nASEightyFiveBuilt{} programs as terms of Lean, built by the compiler's Lean version at the frozen file's places,
whose validity and well-formedness follow from one kernel certificate per program and one kernel check of the file's names,
stage sizes and places (Appendix~\ref{app:deviations}). For both theorems,
and for the validity, well-formedness and answer certificates they use, Lean prints only the three standard axioms. That this file is
the frozen file with \nASEightyFiveBuilt{} programs is a data check by Lean's compiled evaluation, outside the proof: written as text, its gate layers are byte for
byte those of the frozen file with \nASEightyFiveBuilt{} programs (\nALinkLines{} lines, sha256 beginning \texttt{\nALinkSha}). A separate script, written
independently, confirms this from the frozen file's own gate layers, and that the file of its programs but the last is the frozen
file with the units of the last program removed; given a planted mismatch, it reports the difference. Likewise,
\texttt{VC.InstF25Std.correct\_F25\_final} and \texttt{removal\_F25\_final} state the conclusions of \texttt{correct\_F25} and
\texttt{removal\_F25} for the certificates' files \texttt{VC.Pc4B.F25.F} and \texttt{VC.Pc4B.F23.F}, the second's programs being the
first's \nAFourBProgramsSmall{} state machines (\texttt{progs23\_eq}); for both theorems and the facts they use Lean prints only the
three standard axioms. Written as text, their gate layers are byte for byte those of the frozen files with
\nAFourBPrograms{} and \nAFourBProgramsSmall{} programs (\nALinkFLines{} and \nALinkSLines{} lines, sha256 beginning
\texttt{\nALinkFSha} and \texttt{\nALinkSSha}), again a data check outside the proof.

The instance on the model of Section~\ref{sec:teaching} is in the namespace \texttt{VC.InstS1H}: \texttt{correct\_S1} and
\texttt{removal\_S1} state the same two theorems for the file of the first test, whose \nCOneInstalled{} programs the model wrote, and
for the file of its programs but the last, on the network of that model (\texttt{Models.Q4CC.hostC}, Appendix~\ref{app:trust}), with
the same assumptions and scope; the trained tokens are ordinary there too. Lean prints the standard axioms and the auxiliary axioms of
\texttt{validS1}, \texttt{wfS1\_all} and, for the removal, \texttt{validS1'}; the answer certificates (\texttt{hansS1}) rest on the
standard axioms only. On the standard axioms alone, \texttt{VC.InstS1Std.correct\_S1\_final} and \texttt{removal\_S1\_final} state the
same for the certificates' file \texttt{VC.Pc4B.S1.F} and the file of its programs but the last; written as text, their gate layers
are byte for byte those of the frozen file (\nALinkOLines{} lines, sha256 beginning \texttt{\nALinkOSha}) and of the frozen file with
the units of its last program removed, as a separate script, written independently, confirms.

On the model with the corrected rows that we recommend for use (Appendix~\ref{app:data}), whose network
\texttt{R1.HostC4B\_C2.hostC2} is that of the model as tested with the corrected rows in its input table, the same theorems hold for
the same files with the same assumptions, scope and axioms: \texttt{VC.InstS1C2.correct\_S1} and \texttt{removal\_S1}, and on the
standard axioms alone \texttt{VC.InstS1StdC2.correct\_S1\_final\_C2} and \texttt{removal\_S1\_final\_C2}, for the certificates' files
of \texttt{VC.InstS1Std}, whose data checks above apply unchanged. What changes is proved
again on the standard axioms only: the table certificate on the corrected rows, under which every ordinary row passes
(\nACTwoFilesSame{} of its \nACTwoFilesAll{} Lean files are byte for byte those of the public table's), and the gates and the reading
layer on them; the answer certificates carry over unchanged, since they read only the layers, the final norm and the head.

In the Lean data of the instance on the files with \nAFourBProgramsSmall{} and \nAFourBPrograms{} programs, the program that asks
whether a text has the form of a US ZIP code lists `any other token' at its
first place, sent to its no-answer state, as the compiler itself does: with it the program meets the theorem's well-formedness as
stated, gives no answer on an unlisted token there as the network and the reference do, and compiles to the same units, so the frozen
files are unchanged. Without it the Lean meaning of the program would answer `no' where the network gives no answer, which is why the
assumption excludes places without such a class.

\subsection{The Lean data and the stored model}
\label{app:trust}
As in the earlier paper, Lean's own evaluation ties every constant of the base model to the published checkpoint of Qwen3-4B (revision
\texttt{\nATrustCommit}), whose three files have the sha256 values published with it. For the embedding table, which the checkpoint
also uses as the output head, for each of the \nATrustLayerTensors{} tensors of each of the \nAHostLayers{} layers, and for the final
norm, a theorem states that every entry of the Lean constant is a 16-bit field of a stored row, and Lean's evaluation writes all the
entries as bfloat16 bytes in the checkpoint's order. Their sha256 equal those of the checkpoint's tensors in all \nATrustTensors{}
cases (the embedding table \texttt{\nATrustEsha}\ldots, the final norm \texttt{\nATrustFNsha}\ldots); with two rows of the table
exchanged, as a planted fault, the sha256 differs, so the check can fail. The reading layer, evaluated
the same way, gives exactly the canonical text of its stored file (\texttt{\nATrustReadsha}\ldots), and an independent reader finds the
stored file and the Lean source of the layer identical, row by row.

For the model of Section~\ref{sec:teaching}, the table evaluates to the public table with rows \nATrustRowsFrom{} to
\nATrustRowsTo{} replaced by the trained rows; \nATrustFilesSame{} of the \nATrustFilesAll{} Lean files of this table are byte for byte
those of the public table, and Lean's kernel checks the table certificate on the others, on the standard axioms only. Its output head is the public table with the mark's row, \nATrustMarkRow{}, replaced by the designed row, and Lean's evaluation
shows it: the head's rows around the mark are the public rows with the designed row between them, and its final norm is the public
one. At a mark, every file takes the marker row as its embedding, not a row of the table.

Trusted here are Lean's compiled evaluation and sha256, two short programs that cut each tensor's bytes out of the checkpoint files
and write the stored reading layer as canonical text, and the published file hashes. The layers that hold the programs are not data of
the model: they are constants of the certificates, whose conditions Lean's kernel checks. For each of the \nAAnswerTokens{} answer certificates, Lean's kernel checks that it uses this base model's output head and final
norm.

\paragraph{The file that the machine runs.} The weight file of each real-model run is assembled by a script: it writes the tensors
of the added layers from the stored layer files, places them in front of the \nAHostLayers{} layers of the public checkpoint and
renumbers those layers, sets the mark's embedding (row \nATrustMarkRow{}) to its designed row, and stores the output head as a
separate copy of the public embedding table, which the public checkpoint uses for both. A second script checks each of the
\nABuiltTensors{} tensors of the built file with \nAFourBPrograms{} programs: each of the \nATrustTensors{} public tensors has the
same bytes (sha256) as in the checkpoint, except the mark's embedding, which equals its stored row; the head equals the
public table; and the \nABuiltAdded{} tensors of the \nAFourBLayers{} added layers equal, byte for byte, the tensors that the stored
layer files describe. The build gave the same file (\texttt{\nABuiltSha}\ldots) on \nABuiltMachines{} machines. The same check
passes for the file with \nAFourBProgramsSmall{} programs and for a file that holds the reading layer alone. Rebuilt against the list of kernel-checked answers, both files came out with the same
layer files, byte for byte, and the larger one as the same built file.

\paragraph{The contract at Qwen3-4B's shapes.} The earlier paper tested its two contracts on two graphics processors and one
central processor~\citep{tomar2026skills}; a recheck of its matrix-product clause at all of its shapes, at the constant $2^{-8}$ and
on every call type, found no violation on an L4 and on an Intel processor (\nACRecheckGpuN{} and \nACRecheckCpuN{} results of the error
bound). At Qwen3-4B's shapes and sizes the earlier paper's tests cover the rounding of single additions and
multiplications and the activation function, which do not depend on shapes, and the norm, the rotation and the attention at the head
size of \nAHeadSize{}, with Qwen3's rotary setting and up to \nACPositions{} positions. The clauses that depend on the shapes of the
matrices or on the width were tested here on an L4 graphics processor, at the contract's own constants and in every way the model calls
a matrix product (plain, batched, padded, and step by step with a cache), at all \nACShapes{} matrix shapes of Qwen3-4B, the output head included:
the exact sums of up to 24 bits, \nACExactN{} results, none wrong; the error bound, \nACBoundN{} results, none outside it (the largest
constant needed was \nACBoundC{}, the contract's is $2^{-8}$); sums whose products are all zero, \nACZeroN{} results, all zero; and
exact short sums (up to $2^8$ units), \nACShortN{} results, none wrong. The norm kept both of its bounds at the lengths \nAHostWidth{}
and \nAHeadSize{}, in \nACNormN{} results. All of these clauses were tested again on the four A100 cards of
the experiments, \nACAHundredN{} results, none wrong. The tested machines forbid reduced-precision reductions inside bfloat16 matrix
products, a setting of PyTorch; with PyTorch's default the exact sums fail (\nACDefaultWrong{} of \nACDefaultN{} results wrong at the
shape \nACDefaultShape{}, and \nACAHundredDefWrong{} of \nACAHundredDefN{} on the A100 cards), so the contract describes the machine
with that setting.

\paragraph{The two tested properties of the machine.} Beyond the earlier paper's contract, the theorem assumes that identical weight
rows give identical outputs, and the corollary on the changed file that an output entry depends only on its own weight row, each at every
shape of the file's matrices and for texts of up to \nATmax{} tokens. The earlier paper tested the first at every shape of
Qwen3-0.6B, its output table included~\citep{tomar2026skills}. Here both were tested on an L4 graphics processor at all
\nAClauseMatrices{} matrices of Qwen3-4B (queries, keys, values, the attention output, gate, up, down and the output head), through the
model's own call of the matrix product in bfloat16, on batches of \nARLBatchA{}, \nARLBatchB{}, \nARLBatchC{} and \nATmax{} positions
and four more sizes, with rows of the input table, raw and normed, the model's own inputs to each matrix, random vectors and, for the
matrices that read the hidden state, every row of the table. With every other weight row replaced by random values, an output row
kept all its bits in \nAClauseKept{} of \nAClauseKept{} cases, and a planted change of the row itself was caught in as many. In a
first run, kept with the results, one planted change went undetected: its random row gave the same output bits at the single
position, as \nAPlantSame\% of random rows do for that row and input; the second run draws again whenever a planted change changes
nothing. Identical weight rows gave identical outputs in
\nAClausePairs{} of \nAClausePairs{} tests of pairs and \nAClauseAllEq{} of \nAClauseAllEq{} tests of matrices whose rows are all
equal. The same program passed both tests again on an A100 card of the kind used in the experiments, at all \nAClauseMatrices{}
matrices, with every planted change shown and its calls of the matrix product giving the model's own outputs bit for bit. Earlier tests, on the keys of the reading layer and at the seven matrices of a layer of Qwen3-0.6B and of Qwen3-4B, passed
as well.
\section{The compiler and its test}
\label{app:compiler}

\subsection{The reading layer of Qwen3-4B}
\label{app:reading}
\paragraph{Anchors and keys.} The mark's embedding holds 1 at \nAAnchors{} anchor columns, columns on which the certified veto vector
(the direction of the table certificate) is zero, and $+0$ elsewhere; at a mark each anchor normalises to exactly \nAAnchorValue{}, and a code $z\,2^{-\nACodeExp}$ to exactly
$z\,2^{-\nACodeExpNorm}$. Every key row of a reading head is the same small multiple of the veto vector plus one negative weight on an anchor
column, in every key dimension. On an ordinary row the key is then a vector with equal negative entries, by the veto certificate; on
the mark it is a vector with equal negative entries too. The key norm sends both to exactly $-1$ in every dimension (the tested
property of identical rows in the box of Section~\ref{sec:proven}), so a mark scores like an ordinary token, and a mark at a reading
place is accepted by no recogniser.

\paragraph{Heads.} The \nAPlaces{} heads of the layer look at the distances 1 to \nAPlaces{}. Each query is a fixed profile shifted in
phase, with a query gain that is a power of two so that the query is exact after its norm. From the exact integer profile over the
kernel-checked rotation table, every head's target leads every other position of a text of up to \nATmax{} tokens (other tokens, earlier
marks and the current mark) by at least \nAHeadMargin{} in the units of its scores, where \nAHeadNeed{} suffice for the contract's
exact copy.

\paragraph{Values and recognisers.} Each value dimension reads one column of the normalised row, so the copied value is an exact number
of the machine, normal or zero, for every token. An input place copies \nAFeatOperand{} feature columns of its token into reserved
columns at the mark, the name place \nAFeatName{}. The recogniser of a token at a place is one unit that computes a gate from at most
\nAGateColumns{} of these columns with whole-number weights of size at most \nAGateWeight{} and parts on the anchors, chosen so that the
gate of its own token is exactly \nAOwnGate{} and the gate of every other ordinary row is at most $-\nAGateBound$ under an error model
of every rounding involved. Certified over all \nAOrdinaryRows{} ordinary rows: the recognisers of the \nAAlphabetClasses{} input
characters (the digits, the letters and the signs) with a smallest relative margin of \nAAlphabetMargin\%, and those of
\nANameClasses{} names (two capital letters that form one token) with \nANameMargin\%; a file uses \nANamesUsed{} of the names. A
recogniser whose gate is \nAOwnGate{} writes its code, $2^{-\nACodeExp}$ in its own column. The layer uses all but \nAColumnsLeft{} of
the \nAColumnsZero{} columns on which the veto vector is zero; the rest are left to the programs' codes.

\subsection{The two templates}
\label{app:templates}
\paragraph{State machines.} The compiler numbers the classes of each place and the states after each place, and represents the transition table
of a place as a function from states to states. Units in the first gate layer join the codes of two neighbouring places into the
composed transition of the pair; later layers compose pairs of pairs. The leftmost branch carries the state reached so far as a code
with one nonzero entry, so each step needs one unit per pair of a state and a class. The end state's code selects the writer's units.

\paragraph{Sum programs.} Units form each sum as a linear combination of the codes of the places, then pick the value of each sum with gates
that fire for exactly one whole value, and evaluate the table in stages: each stage joins at most \nAJoinLimit{} combinations of values
of earlier stages into a new index. A single sum whose table has a period of at most \nAPeriodLimit{} is first reduced modulo the
period. The writer of a sum program keeps ``no answer'' at every reachable combination of values where the table gives none, so the writer adds nothing for a malformed input.

\paragraph{Exactness.} Every code at the mark is a whole multiple $z\,2^{-\nACodeExp}$, and the compiler checks for every program
that the squares of all codes at the mark add up to at most $2^{\nACodeBudget}$ in these units. The norm at the mark then gives each
anchor exactly \nAAnchorValue{} and each code exactly $z\,2^{-\nACodeExpNorm}$. Every gate takes whole values at the mark and every sum
stays within 24 significant bits, where the contract makes it exact. The codes are never erased; they stay in the hidden state at the
mark, each at most 1 in size. The contract is the earlier paper's second contract, \texttt{Kernel.Ok3} in Lean.

\subsection{The writer and the certified answers}
\label{app:writer}
The answer vector of a token $r$ has the entries $\pm\nAAnswerUmax$ or 0: \nAAnswerUmax{} times the sign of the product of $r$'s row of
the tied output head with the final norm's weights. It is written at scale $2^{\nAAnswerExp}$. For each of the \nAAnswerTokens{}
certified tokens, a certificate in the earlier paper's form shows that the vector, written at the mark into any hidden state whose
other entries are bounded, gives $r$ the strictly largest logit after all \nAHostLayers{} layers, all logits finite; the weakest is the token
\texttt{\nAWeakestToken}, with a margin of \nAWeakestMu{} in the units of that certificate.

\subsection{The depth of the test files}
\label{app:depth}
The depths of Section~\ref{sec:capacity} were sized with programs that the compiler built at Qwen3-4B's shapes: for the first test,
\nAOrderDistinctOne{} programs that models wrote during development, and for the library, the \nAOrderDistinctTwo{} programs that a script wrote from its code and
that compile. An order installs \nAOrderProgsOne{} and \nAOrderProgsTwo{} programs, each distinct program once and
the rest repeated. In a first run every order permuted one fixed set of programs; then \nAEnoughOne{} and \nAEnoughTwo{} added layers
left room for every program in all \nAOrders{} orders. In a second run the repeated programs were drawn anew for every order: in
\nAOrdersFurther{} further orders, none had a program refused at \nAStreamOneAdded{} and \nAStreamTwoAdded{} added layers, while with
one layer fewer \nAOrderRefusedOne\% of the orders of the first test and \nAOrderRefusedTwo\% of those of the library had at least one program
refused.

The frozen test files are valid. For the first test's file with its \nAPcOneN{} programs, the certificates of
Appendix~\ref{app:deviations} give its validity and the well-formedness of its programs on the standard axioms. For the library and the
second test, the Lean version of the compiler, run by compiled evaluation on each frozen file's own inputs, decides the validity check
and the well-formedness of every program (\nAEvalTwoN{} of \nAEvalTwoN{} and \nAEvalThreeB{} of \nAEvalThreeB{}) and writes the file's
gate layers as text, byte for
byte the text of the frozen file: the library's files with \nAEvalTwoA{} and \nAEvalTwoN{} programs and the second test's files with
\nAEvalThreeA{} and \nAEvalThreeB{}. The two files without programs, which that version refuses to build from an empty list, as
designed, were written out by a test helper and pass the same check.
For the first test, the library and the second test, the last file with every program after the tenth removed is, byte for byte,
the file after ten installations, and with all programs removed, the file before any installation; with one unit of a removed
program left in, the check finds the difference.

\subsection{What the compiler refuses, and the library}
\label{app:refuses}
\label{app:library}
The compiler refuses a program, and says why, instead of building layers it cannot prove. Among the requests of Section~\ref{sec:decisive}, three have no program
at all: copying the token just before the mark, copying the token two places before it, and deciding whether two arbitrary tokens
are equal. They fit neither kind, as the written plan of the test predicted. The fourth refused request asks for a weekday: its first
lookup stage would join \nAJoinRThirtyFour{} values, more than \nAJoinLimit{}, and its answers are not certified. Of the held-out
programs, tic-tac-toe needs a stage of \nAJoinHEleven{} values, and the comparison of two three-digit numbers a sum from
\nARangeHFifteenLo{} to \nARangeHFifteenHi{} whose table has no period of at most \nAPeriodLimit{}.

For the library, the \nALibKinds{} check-character kinds of the \nALibModules{} modules of
python-stdnum~\citep{dejong2026stdnum} that compute check characters were written as state machines by a script from the library's code, not by the model (Table~\ref{tab:library}).
\nALibValid{} of them compile; \nALibStates{} need more than \nAMaxStates{} states and \nALibPlaces{} more places than the reading layer
has. Each of the \nALibValid{} was checked against stdnum on \nALibRandom{} random, all structured and malformed calls, or on every input
where its format has at most $10^{\nALibFirstAllExp}$ inputs, and a recheck by a separate AI agent repeated these calls and added
further kinds of inputs, \nALibAllMillions{} million calls in all, with no mismatch. For \nALibExhaustive{} of them, each with at most
$10^{\nALibExhaustiveMaxExp}$ inputs, the check is complete: two independent programs, one written by the
same agent, compared each program with python-stdnum~\nAStdnumVersion{} on every input of its format, \nALibExhaustiveBillions{}
billion inputs without a mismatch, and an exact check of these state
machines, without sampling, shows that the text in front of the input cannot change the answer and that a run of characters of a
length that the format does not allow gets none. So the programs of these \nALibExhaustive{} kinds give stdnum's answer on every text.
This is a complete computation, not a Lean proof. For the other \nALibSampled{}, the checks are tests, not proofs: the programs were
built by merging states on sampled completions, and the recheck found false merges in \nALibFalseMerges{} programs, each of which the
compiler refuses. Either way the checks are about the programs; that the layers of a file compute its programs is the theorem's part,
or, for a file without a Lean instance, the simulator's. By module, \nALibModulesAll{} of the \nALibModules{}
have every kind compiled, \nALibModulesSome{} some and \nALibModulesNone{} none. The \nALibSums{} kinds written as sum programs were all
refused: giving no answer on malformed inputs needs a second count beside the weighted sum, after which \nALibSumsValues{} need a single sum
with more than \nAJoinLimit{} values, \nALibSumsJoin{} a stage of more than \nAJoinLimit{} joint values, and \nALibSumsTuples{} more
than two million combinations of sums. Of the programs that compile, \nASEightyFiveRefused{} fail the bounds check of the whole file and
count as refused; the others make the \emph{file with \nASEightyFiveBuilt{} programs}, in \nASEightyFiveLayers{} added layers. Both refused programs are
among the \nALibExhaustive{} checked completely, so \nAFileExhaustive{} of the file's programs are checked completely, on
\nAFileExhaustiveOperands{} inputs. It was built before
the list of kernel-checked answers existed; rebuilt against that list, it came out the same, byte for byte, in all
\nASEightyFiveBlocks{} of its block files, with none of its programs refused, and it passed the checks of the file again. That file
is frozen; the sha256 of the list of its files begins \texttt{\nASEightyFiveFreezeSha}.

The details of these checks follow. The complete check of the \nALibExhaustive{} kinds was run twice:
by the script that checks the library, and by a separate AI agent with its own code, which calls stdnum directly. Their counts agree
for every program and every length of its inputs: \nALibExhaustiveOperands{} inputs, of which stdnum answers
\nALibExhaustiveAnswered{}, and on every input the program gives stdnum's answer, or none where stdnum gives none.{} The exact check of
the state machines, also by the separate agent, follows every state that the places in front of the input can lead to, for every length of the input. All
\nALibPrefixPass{} programs that compile pass it, and it catches each of the \nALibPrefixPlanted{} planted faults. For \nALibPrefixFull{}
of them, whose longest input fills all the places they read, it leaves out the texts in which all these places hold input
characters; they are among the kinds checked on samples. The recheck by the same agent repeated the \nALibClaimedCalls{}
calls of the first check, added \nALibExtraCalls{} calls on further inputs (of uniform length, with text in front, and skewed), and
\nALibInjectCalls{} calls on inputs that contain constants from each module's own source code; none gave a mismatch. The programs
were built by merging states of a state machine on sampled completions, which can merge two states that differ only on rare inputs.
The recheck found \nALibFalseMerges{} such false merges, each in a program
that the compiler refuses. The one refused for its \nAFalseMergeStates{} states is wrong on \nAFalseMergeWrong{} of \nAFalseMergeOf{}
skewed inputs and on \nAInjectControlWrong{} of \nAInjectControlOf{} inputs with injected constants, so the last test does catch
such a merge; the one refused for its \nAFalseMergeTwoPlaces{} places is wrong on \nAFalseMergeTwoWrong{} of \nAFalseMergeTwoOf{}
inputs whose last \nAFalseMergeTwoDigits{} characters are digits, all of which stdnum answers. A validity gate in the writer of sum programs, which would admit sums
programs whose malformed inputs the sum alone cannot recognise, is the next step and not part of the compiler tested here.

\paragraph{Next steps.} With the compiler of this paper, \nAStreamOneFit{} of the \nAStreamOneRules{} rules of the first test compile: for
each, a program was written from the rule and its reference function alone, built into a Qwen3-4B file of its own, and run in the exact
simulator against the reference function, \nAStreamOneCalls{} calls without a mismatch; \nAStreamOneFitA{} are state machines and
\nAStreamOneFitB{} use sums. The first test's own learning step installed \nCOneInstalled{} (Section~\ref{sec:extension}). Two changes would
let the compiler accept more programs; neither is part of the compiler tested here. The first is a weaker class rule in the planner of
sum programs: two values of a sum would share a class unless some occurring combination of the other sums tells them apart. By the count of
the front end of Section~\ref{sec:teaching}, it would admit \nANextClassMore{} more of the \nANextClassOf{} rules of the first test. The
correctness of sum programs rests on the planner's final check over every reachable combination of values, not on the class rule, so the work
is a change to the compiler and to its Lean version, new proofs of two general lemmas about the map from values to classes, and the
regression tests. The second is the period rule beside a
count of wrong characters with two classes, none or at least one. It would admit check sums modulo \nANextModulus{} that give no answer
on malformed inputs, a common kind of check sum, among them, by the same count, \nANextPeriodMore{} more rule of the first test,
built on the general proof of staged lookups. That general proof stands:
programs with sums, with any number of stages within the compiler's limits, are within the scope of the same theorem as state machines
(Section~\ref{sec:proven} says for which files its hypotheses are discharged).

\begin{table}[tp]
\centering\small
\begin{tabular}{@{}l r@{}}
\toprule
decision of the compiler & kinds \\
\midrule
state machine compiles & 87 \\
state machine needs 17 to more than 128 states (at most 16) & 42 \\
state machine reads 17 to 26 places (at most 16) & 14 \\
\midrule
sums form: one sum over more than 256 values & 15 \\
sums form: a lookup stage over more than 256 joint values & 13 \\
sums form: more than 2,000,000 reachable combinations & 1 \\
\bottomrule
\end{tabular}
\caption{The compiler's decisions on the \nALibKinds{} check-character kinds of python-stdnum, each written as a state machine, and on
the \nALibSums{} kinds also written as sum programs.}
\label{tab:library}
\end{table}

\subsection{The test of the compiler, program by program}
\label{app:decisive}
The target of Section~\ref{sec:decisive} had four parts: (a) at least \nABarReq{} of the \nAReqTotal{} one-line requests of the earlier
paper and at least \nABarNew{} of \nANewTotal{} new programs compile without hand work; (b) every added layer passes the earlier paper's
block check, unchanged; (c) every compiled program is right on \nABarRandom{} random inputs and on all of its structured inputs (for
example every single substitution and adjacent transposition of \nAStructBases{} random inputs for check characters, and every input
of a program with at most \nAStructAll{} inputs), both in the exact simulator and in the real model; (d) at most \nABarLayers{} added
layers, with programs that read \nABarWlow{} and \nABarW{} places among them. Of the compiled programs, \nAWsixteenCount{} read
\nABarW{} places and \nAWfifteenCount{} read \nABarWlow{}; the \nASimInputs{} inputs were \nASimRandom{} random and \nASimStructured{}
structured. The agent that recounted the test used its own versions of all \nACompiled{} reference functions, written from the standard
definitions, and recounted the held-out programs too; these took \nAHeldMinLayers{} to \nAHeldMaxLayers{} added layers. The test ran with
the first version of the compiler, fixed by a checksum before the test; the version used in this paper, which takes the base model's shape as
a parameter, gives the same layers byte for byte at Qwen3-0.6B's shape (\nARegressFiles{} of \nARegressFiles{} files of the test,
\nARegressHeld{} of \nARegressHeld{} of the held-out programs, and \nARegressLink{} of \nARegressLink{} layer files of each of two files
that hold several programs). On Qwen3-4B, the first two files of this version, in \nAFourBLayers{} added layers, answered all
\nAFourBCalls{} calls of their tests in the exact simulator as the programs require (right where a program answers, no answer written where it gives none), rechecked by a separate AI agent from the raw files. Tables~\ref{tab:requests} and \ref{tab:new} list every program of
the test with its form, its size and the number of its inputs answered right; Table~\ref{tab:heldout} lists the held-out programs. Over all inputs of the test in the real model, the smallest lead of the
answer's logit over the second largest logit was \nARecountGap{}.

\subsection{The first files on Qwen3-4B, on the real model}
\label{app:fourb}
The weight files of these runs are those of Appendix~\ref{app:trust}. The larger file, with \nAFourBPrograms{} programs, answered all
\nARealFourBCalls{} calls of its test that are due an answer right, and both files answered all \nARealFourBSmallCalls{} such calls of
the smaller file's test right. That test has \nARealPairTexts{} texts. On the \nARealPairClaim{} of them that call neither of the two
programs that only the larger file holds, the two files gave the same logits, bit for bit, at every position; \nARealPairOutside{} of
these have their first mark too early for the theorem's domain and agree as well. The other \nARealPairForeign{} texts call one of the
two programs in the larger file only; \nARealPairDiffer{} of them differ, each at one position, the mark. Written again with a name that
neither file has, each equal to its first version but for that one token, these texts give the same logits in both files, bit for bit,
at every position, so all \nARealPairAll{} texts of the test agree in a form that calls no program of the larger file only. On \nARealPlain{} texts
without the mark, the larger file, the smaller file and the public model gave the same logits, bit for bit. Against a file that holds
the reading layer alone, the larger file gave the same logits on all \nARealROnoCall{} texts that call none of its programs. On
\nARealROMalformed{} calls with malformed inputs, where the called program gives no answer, \nARealROMalformedDiffer{} texts differ,
each at one position, the mark, as Theorem~\ref{thm:correct} allows: the values of the program's computation stay there. In
\nARealROTopChanges{} of them the largest logit at the mark belongs to another token, so after no answer the model can go on
differently, as Section~\ref{sec:proven} says.

\begin{table}[p]
\centering\scriptsize
\begin{tabular}{@{}l p{6.4cm} c r r r r r@{}}
\toprule
id & program & form & $W$ & $S$ / $m$ & layers & random & structured \\
\midrule
r01 & The last digit of the number before the mark & A & 1 & 10 & 3 & 1,000 & 1,000 \\
r02 & The first digit of the number before the mark & A & 16 & 11 & 6 & 1,000 & 1,000 \\
r03 & The number of digits of the number before the mark (1-9) & A & 10 & 9 & 6 & 1,000 & 1,000 \\
r04 & ``even'' or ``odd'' for the number before the mark & A & 1 & 2 & 3 & 1,000 & 1,000 \\
r05 & The Luhn check digit of the 15 digits before the mark & A & 15 & 10 & 6 & 1,000 & 15,000 \\
r06 & The digit sum mod 10 of the 15 digits before the mark & A & 15 & 10 & 6 & 1,000 & none \\
r07 & The digit sum mod 9 of the 15 digits before the mark & A & 15 & 9 & 6 & 1,000 & none \\
r08 & The ISBN-10 check character of the 9 digits before the mark & A & 9 & 11 & 6 & 1,000 & 9,000 \\
r09 & The EAN-13 check digit of the 12 digits before the mark & A & 12 & 10 & 6 & 1,000 & 12,000 \\
r10 & The larger of the two digits just before the mark & A & 2 & 10 & 3 & 1,000 & 100 \\
r11 & The smaller of the two digits just before the mark & A & 2 & 10 & 3 & 1,000 & 100 \\
r12 & The sum mod 10 of the two digits just before the mark & A & 2 & 10 & 3 & 1,000 & 100 \\
r13 & The absolute difference of the two digits just before the mark & A & 2 & 10 & 3 & 1,000 & 100 \\
r14 & The product mod 10 of the two digits just before the mark & A & 2 & 10 & 3 & 1,000 & 100 \\
r15 & ``yes'' if the number before the mark is divisible by 3, else ``no'' & A & 15 & 3 & 6 & 1,000 & none \\
r16 & ``yes'' if the number before the mark is divisible by 4, else ``no'' & A & 15 & 2 & 6 & 1,000 & none \\
r17 & ``yes'' if the number before the mark is divisible by 5, else ``no'' & A & 15 & 2 & 6 & 1,000 & none \\
r18 & ``yes'' if the number before the mark is divisible by 11, else ``no'' & A & 15 & 11 & 6 & 1,000 & none \\
r19 & The token just before the mark (echo) & \multicolumn{6}{p{5.0cm}}{refused: no program: fits neither form} \\
r20 & The token two places before the mark & \multicolumn{6}{p{5.0cm}}{refused: no program: fits neither form} \\
r21 & The most frequent digit among the last 5 digits before the mark (ties: the smallest) & B & 5 & 10 & 10 & 1,000 & 100,000 \\
r22 & How many times the digit 7 occurs in the number before the mark (0-9) & A & 15 & 10 & 6 & 1,000 & none \\
r23 & ``yes'' if the 6-digit number before the mark is a palindrome, else ``no'' & B & 6 & 3 & 4 & 1,000 & 1,000 \\
r24 & ``yes'' if the 6 digits before the mark are strictly increasing, else ``no'' & A & 6 & 6 & 5 & 1,000 & 1,000 \\
r25 & The 6-digit number before the mark mod 7 & A & 6 & 7 & 5 & 1,000 & none \\
r26 & The hexadecimal digit of the number before the mark when it is below 16 & A & 2 & 16 & 3 & 1,000 & 16 \\
r27 & The Roman numeral token of a single digit 1-9 & A & 1 & 7 & 3 & 1,000 & 9 \\
r28 & The next letter of the alphabet after a single-letter token & B & 1 & 1 & 2 & 1,000 & 25 \\
r29 & ``yes'' if the two tokens before the mark are equal, else ``no'' & \multicolumn{6}{p{5.0cm}}{refused: no program: fits neither form} \\
r30 & The digit that completes the number to a multiple of 10 (10 - last digit, mod 10) & A & 1 & 10 & 3 & 1,000 & 1,000 \\
r31 & The Verhoeff check digit of the 15 digits before the mark & A & 15 & 10 & 6 & 1,000 & 15,000 \\
r32 & The Damm check digit of the 15 digits before the mark & A & 15 & 10 & 6 & 1,000 & 15,000 \\
r33 & The IBAN-style mod-97 check of the 6-digit number before the mark (first of its 2 digits) & B & 6 & 1 & 3 & 1,000 & 6,000 \\
r34 & The day of the week for a date written as YYYY-MM-DD & \multicolumn{6}{p{5.0cm}}{refused: a lookup stage of 912 values} \\
r35 & The parity bit of the binary string before the mark & A & 15 & 2 & 6 & 1,000 & 32,768 \\
\bottomrule
\end{tabular}
\caption{The \nAReqTotal{} requests of the earlier paper in the test of Section~\ref{sec:decisive}. Form A is a state machine with $S$ states at most after
any place, form B a sum program with $m$ sums; $W$ is the number of places read. The last two columns count the inputs answered
right; every one of them was answered right both in the exact simulator and in the real Qwen3-0.6B, and both counts equal the number of
inputs.}
\label{tab:requests}
\end{table}

\begin{table}[p]
\centering\scriptsize
\begin{tabular}{@{}l p{6.4cm} c r r r r r@{}}
\toprule
id & program & form & $W$ & $S$ / $m$ & layers & random & structured \\
\midrule
n01 & VIN check character of the 16 characters before the mark & A & 16 & 11 & 6 & 1,000 & 52,800 \\
n02 & Valid calendar date YYYYMMDD with leap years & A & 8 & 6 & 5 & 1,000 & 2,010,000 \\
n03 & Balanced brackets of depth at most 4 over 16 places & A & 16 & 4 & 6 & 1,000 & 65,536 \\
n04 & UPC-A check digit of 11 digits & A & 11 & 10 & 6 & 1,000 & 11,000 \\
n05 & ABA routing number check digit of 8 digits (weights 3, 7, 1) & A & 8 & 10 & 5 & 1,000 & 8,000 \\
n06 & ISSN check character of 7 digits (mod 11; 0-9 or X) & A & 7 & 11 & 5 & 1,000 & 7,000 \\
n07 & Check digit with weights 7, 3, 1 of 9 digits & A & 9 & 10 & 6 & 1,000 & 9,000 \\
n08 & Binary number of 16 bits divisible by 3 & A & 16 & 3 & 6 & 1,000 & 65,536 \\
n09 & Binary number of 16 bits divisible by 7 & A & 16 & 7 & 6 & 1,000 & 65,536 \\
n10 & Valid time HH:MM, 5 places & A & 5 & 3 & 5 & 1,000 & 10,000 \\
n11 & Valid IPv4 octet, 3 digits 000-255 & A & 3 & 3 & 4 & 1,000 & 1,000 \\
n12 & US ZIP code format: 5 digits, or 5 digits, a hyphen and 4 digits & A & 11 & 3 & 6 & 1,000 & 1,000 \\
n13 & Card network from the first 6 digits (Visa, Mastercard, Amex, other) & A & 6 & 6 & 5 & 1,000 & none \\
n14 & Hamming(7,4) syndrome of 7 bits (answer 0-7) & A & 7 & 8 & 5 & 1,000 & 128 \\
n15 & Odd parity of 16 bits & A & 16 & 2 & 6 & 1,000 & 65,536 \\
n16 & No two equal adjacent digits among 12 digits & A & 12 & 11 & 6 & 1,000 & none \\
n17 & Digits non-decreasing among 12 digits & A & 12 & 11 & 6 & 1,000 & 1,000 \\
n18 & Number of the digit 0 among 15 digits, mod 5 & A & 15 & 5 & 6 & 1,000 & none \\
n19 & Valid hexadecimal colour code: ``\#'' and 6 hexadecimal digits, 7 places & A & 7 & 2 & 5 & 1,000 & 1,000 \\
n20 & Valid Roman numeral from 1 to 39 over the letters I, V, X, up to 6 places & A & 7 & 6 & 5 & 1,000 & 2,092 \\
\bottomrule
\end{tabular}
\caption{The \nANewTotal{} new programs of the test of Section~\ref{sec:decisive}. Columns as in Table~\ref{tab:requests}.}
\label{tab:new}
\end{table}

\begin{table}[p]
\centering\scriptsize
\begin{tabular}{@{}l p{6.4cm} c r r r r r@{}}
\toprule
id & program & form & $W$ & $S$ / $m$ & layers & random & structured \\
\midrule
h01 & The 4-bit CRC (generator x\textasciicircum{}4 + x + 1) of the 16 bits before the mark, as one hexadecimal digit & A & 16 & 16 & 6 & 1,000 & 65,536 \\
h02 & The ORCID iD check character (ISO 7064 MOD 11-2) of the 15 digits before the mark & A & 15 & 11 & 6 & 1,000 & 15,000 \\
h03 & The check digit of a freight container number (ISO 6346) from the 10 characters before the mark & A & 10 & 11 & 6 & 1,000 & 13,909 \\
h04 & The CUSIP check digit of the 8 characters before the mark & A & 8 & 10 & 5 & 1,000 & 28,800 \\
h05 & The ISO 7064 MOD 11,10 check digit of the 10 digits before the mark & A & 10 & 10 & 6 & 1,000 & 10,000 \\
h06 & ``yes'' if the 4-digit year before the mark is a leap year of the Gregorian calendar, else ``no'' & A & 4 & 3 & 4 & 1,000 & 10,000 \\
h07 & The longest winning streak in the 9 results before the mark & A & 9 & 16 & 6 & 1,000 & 512 \\
h08 & The winner of a tennis game from the 10 points before the mark & A & 10 & 5 & 6 & 1,000 & 1,024 \\
h09 & ``yes'' if the 9 characters before the mark form a valid UK National Insurance number, else ``no'' & A & 9 & 7 & 6 & 1,000 & none \\
h10 & The floor of a lift after the 12 moves before the mark & A & 12 & 10 & 6 & 1,000 & 4,096 \\
h11 & ``yes'' if X has three in a row on the tic-tac-toe board before the mark, else ``no'' & \multicolumn{6}{p{5.0cm}}{refused: a lookup stage of 484 values} \\
h12 & The taxicab distance of a robot from its start after the 8 moves before the mark & B & 8 & 2 & 3 & 1,000 & 65,536 \\
h13 & ``yes'' if a knight can move from the first to the second chess square before the mark, else ``no'' & B & 4 & 2 & 3 & 1,000 & 4,096 \\
h14 & The last digit of a\textasciicircum{}b for the digit a and the two-digit exponent b before the mark & B & 4 & 2 & 3 & 1,000 & 1,000 \\
h15 & ``yes'' if the first of the two 3-digit numbers before the mark is larger than the second, else ``no'' & \multicolumn{6}{p{5.0cm}}{refused: one sum of range -999..999, no period of at most 128} \\
\bottomrule
\end{tabular}
\caption{The \nAHeldTotal{} held-out programs, written after the target was fixed by a separate AI agent that had not seen the compiler.
Columns as in Table~\ref{tab:requests}.}
\label{tab:heldout}
\end{table}
\section{Settings of the trained rows}\label{app:settings}
Table~\ref{tab:settings} lists every setting that we tried, in the order in which the runs ended, with its results on development data. What changed from run to run was mostly the form of the answer and the training texts. The texts use 1,166 groups of programs; we wrote 66 of them, and the public Qwen3-14B wrote the others. The model's own earlier answers to ordinary prompts are mixed in. The last pass has 40,000 requests and takes 23 minutes on four A100 cards.
\begin{itemize}
\item Runs 1 to 7 and 9: the model writes only the call. The number of rows, their places and the step size are tried out.
\item Runs 8 and 10 to 16: the model repeats the line of the program before the call. Rows that keep the conditions of Appendix~\ref{app:conditions} during training do as well as free ones.
\item From run 17 on the texts contain programs that differ in one detail. Wrong calls become rarer, but fitting programs are missed more often.
\item From run 20 on some texts show a program that gives no answer, and what to do then.
\item From run 22 on the texts also contain groups of everyday programs with one theme and different questions.
\item Runs 21 and 22 taught the model to state the length of the input in the line ``Needed''. It miscounted long inputs and then rejected the right program. From run 23 on the line has no length.
\item In run 23 the line ``Needed'' always used other words than the list. Requests that named a program directly were then sometimes lost. In runs 24 and 25 it could use the words of the list, and wrong calls became more frequent. From run 26 on the line keeps the words of the request if the request names the thing, and uses other words if it only describes it.
\item The rule for the choice was written down before the last round: the highest mean of the four columns ``3'' and ``practice''. It took run 26. The runs 24 and 25 were stopped before all four tests were done; even with full marks in the missing one they would have come behind.
\item The corrected rows of Section~\ref{sec:results} come from one more pass after run 26, over 40,000 other requests with a step size of 0.02, with the right embedding of the mark. The runs of Table~\ref{tab:settings} were trained and measured with the wrong one. Table~\ref{tab:rows} compares both sets of rows with the right one. The rule for the choice prefers the corrected rows: the mean of its four shares is 0.893 against 0.873.
\end{itemize}

\begin{table}[p]
\centering\scriptsize\setlength{\tabcolsep}{4pt}
\begin{tabular}{rlcrrrrrrrrrrr}
\toprule
 & & & & & & \multicolumn{4}{c}{a program fits: right} & \multicolumn{4}{c}{none fits: said so} \\
\cmidrule(lr){7-10}\cmidrule(lr){11-14}
No. & rows & form & texts & step & from & 1 & 2 & 3 & practice & 1 & 2 & 3 & practice \\
\midrule
1 & 64 (0) & a & 12 & 0.03 & -- & -- & -- & -- & -- & 33.3 & -- & -- & -- \\
2 & 64 (0) & a & 12 & 0.1 & -- & -- & -- & -- & -- & 56.0 & -- & -- & -- \\
3 & 64 (32) & a & 12 & 0.03 & -- & -- & -- & -- & -- & 35.3 & -- & -- & -- \\
4 & 64 (32) & a & 12 & 0.1 & -- & -- & -- & -- & -- & 60.3 & -- & -- & -- \\
5 & 128 (64) & a & 12 & 0.03 & -- & -- & -- & -- & -- & 87.7 & -- & -- & -- \\
6 & 64 (64) & a & 12 & 0.03 & -- & -- & -- & -- & -- & 78.0 & -- & -- & -- \\
7 & 128 (64) & a & 12 & 0.03 & -- & 74.8 & -- & -- & -- & 37.3 & -- & -- & -- \\
8 & 128 (64) & b & 12 & 0.03 & -- & 81.5 & -- & -- & -- & 87.7 & -- & -- & -- \\
9 & 128 (64) & a & 80 & 0.03 & -- & 88.8 & -- & -- & -- & 90.0 & -- & -- & -- \\
10 & 128 (64) & c & 12 & 0.03 & -- & 77.8 & -- & -- & -- & 55.7 & -- & -- & -- \\
11 & 128 (64) & c & 12 & 0.03 & -- & 82.0 & -- & -- & -- & 64.3 & -- & -- & -- \\
12 & 250 (125) & b & 12 & 0.03 & -- & 81.0 & -- & -- & -- & 70.3 & -- & -- & -- \\
13 & 128 (64) & b & 12 & 0.03 & -- & 82.2 & -- & -- & -- & 89.3 & -- & -- & -- \\
14 & 128 (64) & b & 120 & 0.03 & 9 & 93.3 & -- & -- & -- & 86.0 & -- & -- & -- \\
15 & 128 (64) & b & 12 & 0.02 & 14 & -- & -- & -- & 93.0 & 90.3 & -- & -- & 82.7 \\
16 & 128 (64) & d & 12 & 0.02 & 14 & -- & -- & -- & 90.6 & -- & -- & -- & 75.8 \\
17 & 128 (64) & d & 40 & 0.02 & 14 & -- & -- & -- & 88.5 & 89.0 & 92.4 & -- & 88.2 \\
18 & 128 (64) & e & 40 & 0.02 & 14 & -- & -- & -- & 90.6 & 97.0 & 81.6 & -- & 86.4 \\
19 & 128 (64) & b & 40 & 0.02 & 14 & -- & -- & -- & 90.6 & 96.3 & 84.2 & -- & 86.0 \\
20 & 128 (64) & d & 40 & 0.02 & 17 & -- & -- & -- & -- & -- & -- & -- & 93.1 \\
21 & 128 (64) & f & 40 & 0.02 & 17 & -- & 86.8 & 77.8 & 89.7 & 98.3 & 92.6 & 59.4 & 97.8 \\
22 & 128 (64) & f & 40 & 0.02 & 21 & -- & 92.0 & 83.0 & 91.3 & 99.0 & 95.8 & 73.4 & 98.4 \\
23 & 128 (64) & f & 40 & 0.02 & 21 & -- & 91.0 & 83.7 & 90.6 & 98.7 & 96.4 & 73.6 & 98.5 \\
24 & 128 (64) & f & 40 & 0.02 & 22 & -- & -- & -- & 93.8 & 99.0 & 93.8 & 60.2 & 96.4 \\
25 & 128 (64) & f & 40 & 0.02 & 23 & -- & -- & -- & 93.1 & -- & 94.4 & 64.8 & 95.5 \\
26 & 128 (64) & f & 40 & 0.02 & 23 & -- & 90.0 & 85.2 & 96.1 & 98.0 & 96.4 & 78.2 & 98.0 \\
27 & 128 (64) & f & 40 & 0.03 & 23 & -- & 87.8 & 84.3 & 96.2 & 98.3 & 96.0 & 77.8 & 98.0 \\
28 & 128 (64) & f & 80 & 0.03 & 23 & -- & 90.5 & 85.2 & 94.8 & 98.0 & 95.2 & 79.2 & 97.8 \\
\bottomrule
\end{tabular}
\caption{All settings of the trained rows. Rows: number of trained rows, in brackets how many of them stand at the end of the prompt. Form of the answer before the call: a nothing; b the line of the program; c the same with the name behind the text; d the closest line and whether it fits; e what is needed, then the line; f what is needed, the closest line and whether it fits. Texts: in thousands, counted with repetitions. From: the run whose rows were the starting point. The columns on the left give the share of right answers in percent on three sets of requests with held-out made-up programs, of which 20 to 37\% fit no program, and on the practice tasks with 48 installed programs. The columns on the right give the share of requests that no program fits and for which the model said so: 1 other programs, 2 programs that differ in one detail, 3 programs of the same theme, and the practice tasks.}\label{tab:settings}
\end{table}

\begin{table}[tp]\centering\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{lrrrrr}
\toprule
Requests & number & rows & corrected & low rank & public \\
\midrule
made-up programs that the training left out & 600 & 84.0 & 85.3 & 85.5 & 79.3 \\
nothing fits, but one program is of the same theme & 500 & 75.0 & 78.8 & 88.8 & 54.7 \\
practice tasks, all 48 installed & 1080 & 96.5 & 94.9 & 94.9 & -- \\
practice tasks, nothing fits & 810 & 93.8 & 98.1 & 98.1 & -- \\
\quad calls although nothing fits & 810 & 6.5 & 4.6 & 1.9 & -- \\
\bottomrule
\end{tabular}
\caption{Requests that the training did not contain, answered right, in percent: by the public file with the trained rows of the test, by the same with the corrected rows (Section~\ref{sec:results}), by a version with low-rank additions (rank 64) to all layers, which was trained in one pass over 80,000 requests, and by the public model, which names the right line of the list after a thought of at most 2,048 tokens (150 requests for each line). All with the embedding of the mark from the real files. A dash means that this was not measured. In the last line less is better.}\label{tab:rows}
\end{table}

\section{Conditions on the trained rows}\label{app:conditions}
The certificates of Section~\ref{sec:proven} were made for the table of the public model, and they must stay valid with the new rows. This gives four conditions for each of the 128 trained input rows.
\begin{itemize}
\item Every entry is nonzero and at least as large as the smallest entry of its column in the public table, so that no threshold of the certificates changes.
\item Along the veto direction of the table certificate the row keeps at least the certified margin.
\item Each of the 621 class gates of the reading layer, for 69 characters and 552 names, still gives the row a value no larger than the bound that its certificate claims.
\item On the 96 columns that the reading heads copy, 32 for characters and 64 for names, each entry is a normal number small enough for the bounds of the file checks.
\end{itemize}
The mark's own input row is 1 at the ten anchor columns and 0 elsewhere. The mark's output row is at right angles to the 71 certified answer vectors as seen through the final norm, and the sum of the absolute values of its entries times the weights of the final norm is at most 174.5, the size of the largest ordinary row.

One script checks the first two conditions and one the first, the third and the fourth, together with the mark's input row. The output row belongs to the answer certificates, which are built again for it. The conditions leave little to pay: rows that had been trained without the third one were moved by at most 2.9\% of their length to fulfil it.

\section{The pages of instructions}\label{app:page}
The public model gets a page, and below it the task: title, form of the input and of the answer, the rule in plain words and three worked examples. The second version of the learning step, used in the second test, has this page:
\begin{lstlisting}
Write a small Python program for the task below. It must define exactly these two functions:

def answer(x): x is one input as a string; return the answer as a string
def example(r): r is a random.Random object; return one random input as a string

example(r) shows which inputs can occur. Over many calls it must be able to return every input that the task allows: every length, and at every place every character that can stand there. It must never return an input that the task does not allow. Where the task leaves the range of a number open, take the values that people would really write, for example years from 1900 to 2099.
answer(x) is only asked for such inputs, so it need not test whether x has the right form, but it must give an allowed answer for every one of them.
Allowed answers: 0 1 2 3 4 5 6 7 8 9 X yes no even odd, one small letter, or I II III IV V VI IX.
Imports from the standard library are allowed. No input or output.

Example 1. Task: the number of vowels (a, e, i, o, u) in a word of 8 small letters.
```python
def answer(x):
    return str(sum(c in "aeiou" for c in x))

def example(r):
    return "".join(r.choice("abcdefghijklmnopqrstuvwxyz") for _ in range(8))
```

Example 2. Task: is the sum of two whole numbers from 0 to 120 even or odd? Input: the two numbers with a colon between them, without zeros in front.
```python
def answer(x):
    a, b = x.split(":")
    return "even" if (int(a) + int(b)) % 2 == 0 else "odd"

def example(r):
    return "%d:%d" % (r.randint(0, 120), r.randint(0, 120))
```
\end{lstlisting}
The page of the first version, used in the first test and for the library, asked for the length of the input and for the characters that can stand at every place:
\begin{lstlisting}
Write a small Python program that turns a short input into an answer. It must define exactly these names:

LENGTH = the number of characters of the input, or a pair (shortest, longest) if inputs differ in length
CHARS = a string with every character that can occur in the input, or a list with one such string for every position, if the positions differ
def answer(x): x is one input as a string; return the answer as a string

answer(x) must give an allowed answer for every string that LENGTH and CHARS allow, also for strange ones, and it must never fail. So declare for every position only what can stand there.
Allowed answers: 0 1 2 3 4 5 6 7 8 9 X yes no even odd, one small letter, or I II III IV V VI IX.
Imports from the standard library are allowed. No input or output.

Example 1. Task: the number of vowels (a, e, i, o, u) in a word of 8 small letters.
```python
LENGTH = 8
CHARS = "abcdefghijklmnopqrstuvwxyz"

def answer(x):
    return str(sum(c in "aeiou" for c in x))
```

Example 2. Task: the value of a byte written as 2 hexadecimal digits, modulo 10.
```python
LENGTH = 2
CHARS = "0123456789abcdef"

def answer(x):
    return str(int(x, 16) % 10)
```
\end{lstlisting}

\paragraph{Questions to the model.} When two groups of functions give different answers for an input, the model gets the task and this request, three times: ``Work out the answer for the input \emph{x} by hand: follow the rule step by step. Do not write a program. End with a line `Answer:' followed by the answer alone. If this text cannot be an input of the task, write `Answer: none'.'' If no answer comes twice, or if it is the answer of neither group, the input is set aside and another one is taken. After eight such inputs without an agreement the rule counts as not learned.

The second version has two more questions. Before the table is built, the model is shown one example of every form of input that the winning functions draw and no worked example shows, at most 16, and it says which of them can be an input of the task. A form that two of three answers refuse is left out. And where the functions of two conversations still differ after the table is built, the model is asked whether such a text can be an input at all. If it can, the comparison goes on with this input.

\section{Earlier experiments with a smaller model}\label{app:small}
Before the experiment of Section~\ref{sec:extension} we ran three planned tests with Qwen3-0.6B. In these tests the original layers were trained, so the statement about an unchanged public model does not hold for them. Each test had a plan with a bar that was fixed with a checksum before the first result. All three bars were missed in at least one point. The results led to the design in the main text.

\paragraph{Using results of an added program in long solutions.} Two added layers write the sum of two numbers of up to five digits after the text ``a + b = ''. We trained the original layers on 24,000 made-up problems with 1 to 10 additions, once with the program in the weights and once without it. In set S the second number of every training sum has at most three digits, in set F all numbers have up to five digits. The tests use numbers of four and five digits. Table~\ref{tab:additions} gives the shares of right final answers.

In the first of these tests the model with the program had to be at least ten points better than a model that was trained to add by itself, on set S and problems with 2 to 5 additions. It was 6.5 points worse [3.1, 10.0]. The program's results were right, but the model misread some of them. For the second of them the added layers also write a vector that marks the place of each digit. The model with the program then answered 97.2\% of the shorter and 97.0\% of the longer problems on set S, and 100.0\% of both on set F. The model that adds by itself fell from 88.6\% to 76.0\% on set S and from 93.6\% to 87.6\% on set F as the problems got longer. Two of the four conditions of the second bar were still missed on set S: the model took over a result that we had changed on purpose in 99.2\% of the cases and not in 99.5\%, and it was 2.8 points behind an outside calculator and not at most one.

The program did not help with grade-school word problems. On the 1,319 problems of GSM8K the model with the program answered 43.7\% rightly after training on set S, and the model that adds by itself 46.0\%. On 254 of these problems with larger numbers it was clearly worse: 12.6\% against 25.7\% on set S, a difference of 13.1 points [7.5, 19.0], and 11.5\% against 17.5\% on set F.

\begin{table}[tp]
\centering\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{llrrrr}
\toprule
 &  & S, 2 to 5 & S, 6 to 10 & F, 2 to 5 & F, 6 to 10 \\
\midrule
addition test 1 & trained to add by itself & 87.7 & 74.5 & 93.1 & 82.9 \\
 & program in the weights & 81.2 & 70.8 & 98.4 & 96.1 \\
 & the same, trained with right results only & 60.2 & 44.5 & 98.8 & 96.9 \\
 & calculator outside the model & 99.9 & 99.8 & 100.0 & 99.9 \\
\addlinespace
addition test 2 & trained to add by itself & 88.6 & 76.0 & 93.6 & 87.6 \\
 & program in the weights & 97.2 & 97.0 & 100.0 & 100.0 \\
 & the same without vectors for the places & 83.7 & 78.7 & 93.9 & 90.5 \\
 & calculator outside the model & 100.0 & 99.9 & 99.9 & 99.8 \\
\bottomrule
\end{tabular}
\caption{Final answers right, in percent, with an addition program in the weights of Qwen3-0.6B. Averages over three training runs on 1,000 problems for each length; ``2 to 5'' is the number of additions in a problem. S and F are the two sets of training problems. Three outputs of addition test 2 that end with ``The answer is'' and not with ``Answer:'' count as answered.}\label{tab:additions}
\end{table}

\paragraph{Programs that are added after the training.} Here the model was trained once to call programs by a name and to use their one-token results. Of 48 programs, 25 were drawn at random to be left out of the training, among them all check characters. After the training these programs were added without any further step. The added layers were simulated here: a script put in the vector that they would write. No real file was built for these calls. Table~\ref{tab:later} shows that programs of a new sort are used almost as well as those of the training, 98.1\% against 99.8\%, and as well as programs outside the model. The bar of 90\% was missed for new programs of known sorts (88.3\%). The reason is two programs. Rows of brackets were often not copied correctly, and in half of the calls for hexadecimal colours the model wrote several characters as one token, so that the program gave no answer. Without these two the share is 98.0\%. When a request used everyday words that do not occur in the list, only 19.0\% were answered rightly, and the right program was called in a quarter of the cases. The texts and the form of the answer in Section~\ref{sec:teaching} are the answer to this.

\begin{table}[tp]
\centering\small
\begin{tabular}{lrr}
\toprule
Requests & program in the weights & program outside the model \\
\midrule
programs of the training & 99.8 [99.4, 100.0] & 99.9 [99.7, 100.0] \\
new programs of known sorts & 88.3 [86.0, 90.6] & 88.1 [85.9, 90.2] \\
new programs of new sorts & 98.1 [97.1, 99.0] & 97.8 [96.6, 98.9] \\
no program fits & 98.7 [97.2, 99.7] & 99.0 [97.7, 100.0] \\
asked for in everyday words & 19.0 [7.4, 31.9] & 23.8 [15.9, 33.7] \\
\bottomrule
\end{tabular}
\caption{Requests answered rightly, in percent, by Qwen3-0.6B after one training on calls. ``New'' programs were added after the training; the added layers are simulated. Averages over three training runs, 95\% intervals.}\label{tab:later}
\end{table}

\paragraph{What the training cost.} On 600 general questions the public model answered 53.3\% rightly. After the training on calls it was between 40.5\% and 48.8\%. With low-rank training instead of training all weights, and with texts that hold the model to its own earlier answers, the share stayed at 54.3\%. The version in the main text does not have the problem, because only rows of unused tokens change.

\paragraph{Many programs trained into one model.} To see what it costs to teach a model 48 calculations by training alone, we trained Qwen3-0.6B on them one after another, with 3,000 worked solutions for each (Table~\ref{tab:sequence}). Without rehearsal it forgets: after 48 calculations it solves 26.7\% of the problems. If every step also trains on 3,000 problems of the earlier calculations and on 1,000 of the model's own answers to other questions, it keeps them all (99.4\%), but its share of right answers to general questions falls from 53.5\% to 16.0\%. Training on all 48 at once gives 99.8\% and 41.5\%. We did not test whether a larger model or a broader rehearsal would lose less.

\begin{table}[tp]
\centering\small
\begin{tabular}{llrrrrrr}
\toprule
 &  & 0 & 1 & 5 & 10 & 25 & 48 \\
\midrule
one after another & programs & -- & 97.5 & 39.5 & 24.0 & 26.7 & 26.7 \\
 & general questions & 53.5 & 16.8 & 8.0 & 4.2 & 14.7 & 12.2 \\
\addlinespace
with rehearsal & programs & -- & 100.0 & 99.5 & 99.5 & 99.8 & 99.4 \\
 & general questions & 53.5 & 40.5 & 38.2 & 30.3 & 19.7 & 16.0 \\
\addlinespace
all at once & programs & -- & -- & -- & -- & -- & 99.8 \\
 & general questions & -- & -- & -- & -- & -- & 41.5 \\
\bottomrule
\end{tabular}
\caption{One Qwen3-0.6B model trained on 48 calculations: right answers in percent after 0 to 48 calculations, on 40 new problems for each calculation learned so far and on 600 general questions. One run for each line. The untrained model answers one question more here (321 of 600) than in the paragraph on what the training cost, because the questions were run in batches of another size.}\label{tab:sequence}
\end{table}

\section{Which model writes the programs}\label{app:size}
Table~\ref{tab:writing} compares six sizes of the same model family on the 48 practice tasks, with three independent tries for each task and up to eight attempts in a try. In the first form the model writes a state machine or a sum over the characters, which is what the compiler takes. In the second form it writes an ordinary function, and Section~\ref{sec:learning} describes how this becomes a table. The second form helps every size, and most the small ones.

\begin{table}[tp]
\centering\small
\begin{tabular}{lrrrrrrrr}
\toprule
Weights (billions) & first & within 8 & wrong & tokens & first & within 8 & wrong & tokens \\
\midrule
0.6 & 0 & 0 & 0 & 29,714 & 23 & 35 & 2 & 21,900 \\
1.7 & 28 & 50 & 2 & 34,248 & 47 & 73 & 6 & 15,789 \\
4 & 65 & 81 & 8 & 18,965 & 87 & 92 & 3 & 5,611 \\
8 & 72 & 83 & 5 & 17,918 & 78 & 94 & 3 & 7,569 \\
14 & -- & -- & -- & -- & 88 & 95 & 3 & 4,078 \\
32 & -- & -- & -- & -- & 89 & 94 & 2 & 4,759 \\
\bottomrule
\end{tabular}
\caption{Programs written by models of different sizes. Left: the model writes state machines or sums. Right: it writes an ordinary function. ``First'' and ``within 8'' are the shares of right programs after one and after at most eight attempts, in percent of 144. ``Wrong'' counts programs that were accepted on three worked examples and failed on at least 5,000 further inputs. ``Tokens'' are written tokens for a program. The two largest models were only asked for functions.}\label{tab:writing}
\end{table}
\clearpage
\section{All rules and all measures of the two tests and the library}\label{app:streams}

\subsection{All measures}\label{app:measures}
Table~\ref{tab:measures} gives the measures of the plans for our file, as tested and with the corrected rows, Table~\ref{tab:ways} compares it with the other methods, and Table~\ref{tab:files} has the comparisons of the real files. In the data and the plans the first test is called stream~1, the library stream~2 and the second test stream~3. In the two tests half of the requests use the words of the rule's title, as the list in the prompt does, and half avoid them. The plan makes no such division for the library. We divided its requests after the test by the word ``check'', which stands in all but one of its titles.

\paragraph{How the answers were computed.} Our files answered without sampling, in batches of 48 requests, or 16 for requests with several inputs, with PyTorch's faster attention. The theorem's assumptions on the machine were tested for one text at a time with plain attention; Table~\ref{tab:files} compares the files in this setting, and with the faster attention and up to eight texts at a time. All runs of our files and all comparisons were on A100 cards, with PyTorch's \texttt{allow\_bf16\_reduced\_precision\_reduction} switched off. A text is inside the theorem up to \nATmax{} tokens with at least \nAFirstMark{} before its first mark. This holds for all requests but \nCTwoListsBeyond{} of the \nCTwoListsFiftyNumber{} library requests with 50 inputs, about half of those in which some check digits are wrong, and one library request with a single input. The public model with rules in its prompt wrote without sampling when it did not think. With thinking its words were drawn at temperature 0.6, and it could write 8,192 tokens for a request and 24,576 for a request with several inputs. For \nCCutLists{} of the \nCCutListsNumber{} library requests with 50 inputs its answer with all rules in the prompt was cut off at the limit.

\paragraph{Time.} One request at a time on one A100 card, an answer takes \nCSecondsSecond{} seconds in the second test and \nCSecondsLibrary{} seconds for the library, as averages over 24 requests. The public model with all rules of the second test in its prompt and with thinking takes \nCSecondsRules{} seconds. The added layers make every token slower: a file with the public model's 36 layers writes \nCSpeedPublic{} tokens a second, the file with \nCThreeInstalled{} programs \nCSpeedSecond, and the file with \nCTwoInstalled{} programs \nCSpeedLibrary.

\paragraph{The choice by the public model alone.} The first plan also asks how well the public model chooses. It read the list and a request and named one line or ``none''. In the first test it named the right program for \nCChoiceFit\% of 300 requests, and it said ``none'' for \nCChoiceNone\% of 300 requests that nothing fits; with thinking these are \nCChoiceFitLong\% and \nCChoiceNoneLong\%. For the library they are \nCChoiceLibraryFit\% and \nCChoiceLibraryNone\%, and with thinking \nCChoiceLibraryFitLong\% and \nCChoiceLibraryNoneLong\%.

The first step of the choice in a separate step has no new token in its prompt either, so there our files, with the new tokens masked, choose as the public model does.

\paragraph{Without a list.} Then the new tokens are masked. In this setting the public file, the files with both sets of rows, and the files with all programs of the second test and of the library chose the same token everywhere: at the \nCMarkWritten{} positions of their answers to the general questions and at the \nCMarkPlain{} positions of 300 plain texts. The mask is needed. Without it the mark would be chosen at \nCMarkWins{} of the first and at \nCMarkPlainWins{} of the second positions.

\paragraph{What a method changes elsewhere.} Table~\ref{tab:elsewhere} compares each model with the public one on texts that have nothing to do with the rules. The training on its own answers was run again for this, with the same settings; the two models answer \nCElseTrainedRules\% (one rule after another) and \nCElseJointRules\% (all rules at once) of the requests for the 50 rules right. For programs in the weights the comparison is that of Table~\ref{tab:files}.

\paragraph{More rules from the library.} Another 63 of its modules compute their check character by calling a different module. We ran the first version of the learning step on their \nCFurtherRules{} rules too: \nCFurtherInstalled{} programs were installed, \nCFurtherRight{} of them right. The model was not asked to use them.

\begin{table}[p]\centering\scriptsize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
 & \multicolumn{2}{c}{first test} & \multicolumn{2}{c}{second test} & \multicolumn{2}{c}{library} & logits that \\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-7}
 & texts & logits & texts & logits & texts & logits & differ \\
\midrule
\multicolumn{8}{@{}l}{\emph{Setting of the theorem: plain attention, one text at a time}} \\
public model, file with all programs & 3{,}294 & 76.4 & 3{,}294 & 76.4 & 3{,}294 & 76.4 & 0 \\
public model, file without programs & 400 & 8.7 & 400 & 8.7 & 400 & 8.7 & 0 \\
file with ten programs, with all & 227 & 11.6 & 190 & 10.4 & 154 & 8.9 & 0 \\
file without programs, with all & 555 & 28.0 & 422 & 27.8 & 560 & 59.7 & 0 \\
\addlinespace\multicolumn{8}{@{}l}{\emph{Setting of use: PyTorch's faster attention, up to eight texts at a time}} \\
public model, file with all programs & 3{,}294 & 76.4 & 3{,}294 & 76.4 & 3{,}294 & 76.4 & 0 \\
file with ten programs, with all & 227 & 11.6 & 190 & 10.4 & 154 & 8.9 & 0 \\
file without programs, with all & 555 & 28.0 & 422 & 27.8 & 560 & 59.7 & 0 \\
\addlinespace\multicolumn{8}{@{}l}{\emph{Calls in all answers}} \\
calls that a program answers & \multicolumn{2}{r}{4{,}620} & \multicolumn{2}{r}{8{,}740} & \multicolumn{2}{r}{21{,}409} & \\
\quad followed by a token other than the answer & \multicolumn{2}{r}{0} & \multicolumn{2}{r}{0} & \multicolumn{2}{r}{0} & \\
the same behind token 4,096, outside the theorem & \multicolumn{2}{r}{0} & \multicolumn{2}{r}{0} & \multicolumn{2}{r}{218} & \\
\quad followed by a token other than the answer & \multicolumn{2}{r}{0} & \multicolumn{2}{r}{0} & \multicolumn{2}{r}{0} & \\
calls without an answer & \multicolumn{2}{r}{234} & \multicolumn{2}{r}{383} & \multicolumn{2}{r}{3{,}447} & \\
\bottomrule
\end{tabular}
\caption{Logits that differ between two model files, compared bit for bit: every logit of every token at every position, in billions; the logits of the \nANewTokens{} new tokens are left out where the public model is one of the two. The texts for the public model are \nCQuestions{} general questions with its answers and 300 plain texts. The files with ten and with all programs are compared on texts that call only the first ten, the files without and with all programs on texts that call nothing. Below: every call in the answers to all requests, on the files as tested.}\label{tab:files}
\end{table}

\begin{table}[p]\centering\scriptsize\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}l*{15}{r}@{}}
\toprule
 & \multicolumn{5}{c}{first test} & \multicolumn{5}{c}{second test} & \multicolumn{5}{c}{library} \\
\cmidrule(lr){2-6}\cmidrule(lr){7-11}\cmidrule(lr){12-16}
 & a & b & c & d & e & a & b & c & d & e & a & b & c & d & e \\
\midrule
programs in the weights & 88.6 & 40 & 66.7 & 50.0 & 3.4 & 75.3 & 45 & 82.8 & 0.0 & 1.6 & 54.2 & 47 & 89.9 & 26.3 & 5.2 \\
the same programs outside & 81.1 & 41 & 6.7 & 0.0 & 3.4 & 61.8 & 46 & 15.6 & 0.0 & 1.6 & 54.3 & 48 & 53.5 & 0.0 & 5.2 \\
LoRA instead of trained rows & 81.4 & 40 & 83.3 & 100.0 & 0.0 & 70.2 & 42 & 90.6 & 100.0 & 0.3 & 55.1 & 47 & 93.9 & 75.8 & 3.2 \\
empty list & 4.4 & 58 & -- & -- & -- & 4.8 & 64 & -- & -- & -- & 3.3 & 73 & -- & -- & -- \\
choice in a separate step & -- & -- & -- & -- & -- & 65.5 & 48 & -- & -- & 1.7 & 75.7 & 68 & -- & -- & 14.5 \\
the same, with thinking & -- & -- & -- & -- & -- & 79.8 & 375 & -- & -- & 2.2 & 85.7 & 538 & -- & -- & 19.8 \\
right rule in the prompt & 87.5 & 130 & 33.3 & 0.0 & -- & 82.4 & 131 & 14.1 & 0.0 & -- & 54.3 & 293 & 1.0 & 0.0 & -- \\
the same, with thinking & 99.4 & 573 & 63.3 & 25.0 & -- & 97.5 & 894 & 57.8 & 0.0 & -- & 93.3 & 1769 & 58.6 & 47.5 & -- \\
all rules in the prompt & 55.3 & 123 & 0.0 & 0.0 & -- & 50.0 & 79 & 3.1 & 0.0 & -- & 25.4 & 298 & 0.0 & 0.0 & -- \\
the same, with thinking & 88.6 & 815 & 50.0 & 25.0 & -- & 84.1 & 972 & 35.9 & 0.0 & -- & 82.1 & 1780 & 19.2 & 10.1 & -- \\
\bottomrule
\end{tabular}
\caption{The same requests with other methods, in percent. a: new requests for rules with an installed program answered right; b: tokens for an answer, on average; c: requests with 50 inputs right for every input; d: the same with some wrong check digits; e: requests that no program fits and in which the model writes a call. A dash means that this was not measured. The first plan's target for LoRA was at least 95\% in column a. The separate step was planned only for the second test.}\label{tab:ways}
\end{table}

\begin{table}[p]\centering\scriptsize\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrr@{}}
\toprule
 & questions & answers & another & logits that \\
 & right, \% & that differ & token, \% & differ, \% \\
\midrule
public model & 76.6 & & & \\
programs in the weights, second test & 76.6 & 0 & 0 & 0 \\
programs in the weights, library & 76.6 & 0 & 0 & 0 \\
trained on its own answers, one rule after another & 76.2 & 713 & 9.7 & 99.4 \\
trained on its own answers, all rules at once & 76.5 & 504 & 7.0 & 98.9 \\
LoRA instead of trained rows & 75.9 & 652 & 7.6 & 99.1 \\
\bottomrule
\end{tabular}
\caption{What each method changes on texts that have nothing to do with the rules. Questions and answers: the \nCQuestions{} general questions without a list, in batches of 128 (in those of Table~\ref{tab:measures} the public model has \nCPublicGeneral\%). Token and logits: the 3,294 texts of Table~\ref{tab:files}, one at a time, without the logits of the \nANewTokens{} new tokens.}\label{tab:elsewhere}
\end{table}

\begin{table}[p]\centering\scriptsize\setlength{\tabcolsep}{1.8pt}
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
 & & \multicolumn{2}{c}{first test} & \multicolumn{2}{c}{second test} & \multicolumn{2}{c}{library} \\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}\cmidrule(lr){7-8}
 & target & as tested & corrected & as tested & corrected & as tested & corrected \\
\midrule
\multicolumn{8}{@{}l}{\emph{Learning}} \\
rules; installed; right & 80\% right & 50; 15; 13 &  & 50; 32; 31 &  & 132; 99; 98 &  \\
tokens written for a rule &  & 74{,}674 &  & 25{,}876 &  & 40{,}414 &  \\
\addlinespace\multicolumn{8}{@{}l}{\emph{New requests, all programs installed}} \\
right &  & 88.6 & 87.2 & 75.3 & 72.7 & 54.2 & 56.3 \\
\quad 95\% interval &  & 78.3--96.9 & 77.8--95.0 & 67.1--82.8 & 62.2--81.6 & 47.7--60.7 & 49.9--62.5 \\
\quad rules with a right program & $\ge 90$ & 92.0 & 91.0 & 75.9 & 72.8 & 54.7 & 56.8 \\
\quad words of the title &  & 97.8 & 93.9 & 94.8 & 88.3 & -- & -- \\
\quad other words &  & 79.4 & 80.6 & 55.7 & 57.0 & -- & -- \\
\quad yes/no rules &  & 90.3 & 85.4 & 70.1 & 65.2 & -- & -- \\
\quad other rules &  & 87.5 & 88.4 & 78.0 & 76.6 & 54.2 & 56.3 \\
\quad with the word ``check'' &  & -- & -- & -- & -- & 68.4 & 71.9 \\
\quad without it &  & -- & -- & -- & -- & 44.2 & 45.4 \\
a wrong answer, not ``none'' &  & 1.1 & 0.6 & 4.0 & 1.0 & 3.7 & 1.0 \\
right line named &  & 94.2 & 94.4 & 88.2 & 88.3 & 73.0 & 72.5 \\
\quad and then refused &  & 4.2 & 3.1 & 8.6 & 7.2 & 17.8 & 16.1 \\
points above programs outside & $\ge -2$ & 7.5 & 6.1 & 13.4 & 10.8 & $-$0.2 & 1.9 \\
tokens for an answer &  & 40 & 42 & 45 & 45 & 47 & 48 \\
\quad share of the public model's & $\le 0.1$ & 0.05 & 0.05 & 0.05 & 0.05 & 0.03 & 0.03 \\
\addlinespace\multicolumn{8}{@{}l}{\emph{Requests for the first ten rules}} \\
right, before the others came &  & 97.9 & 97.9 & 84.2 & 84.2 & 57.8 & 75.0 \\
right, after the last rule &  & 95.8 & 100.0 & 84.2 & 90.0 & 53.1 & 55.2 \\
\quad difference in points & $\ge -3$ & $-$2.1 & 2.1 & 0.0 & 5.8 & $-$4.7 & $-$19.8 \\
\quad 95\% interval &  & $-$12.5 to 8.3 & 0.0 to 8.3 & $-$7.5 to 6.7 & $-$3.3 to 19.2 & $-$18.2 to 9.4 & $-$39.6 to $-$4.2 \\
\addlinespace\multicolumn{8}{@{}l}{\emph{Requests that need two programs}} \\
right &  & 86.0 & 88.5 & 68.5 & 65.5 & 43.5 & 46.0 \\
\addlinespace\multicolumn{8}{@{}l}{\emph{Requests with several inputs, right for every input}} \\
requests for each length &  & 30 & 30 & 64 & 64 & 99 & 99 \\
1 input &  & 70.0 & 86.7 & 89.1 & 87.5 & 89.9 & 94.9 \\
5 inputs &  & 76.7 & 86.7 & 90.6 & 85.9 & 92.9 & 93.9 \\
10 inputs &  & 83.3 & 80.0 & 85.9 & 87.5 & 92.9 & 93.9 \\
20 inputs &  & 83.3 & 80.0 & 89.1 & 85.9 & 90.9 & 92.9 \\
50 inputs & $>$ public & 66.7 & 80.0 & 82.8 & 79.7 & 89.9 & 87.9 \\
\quad the public model &  & 50.0 &  & 35.9 &  & 19.2 &  \\
tokens for 50 inputs &  & 1{,}137 & 1{,}193 & 1{,}274 & 1{,}261 & 1{,}575 & 1{,}577 \\
\quad share of the public model's &  & 0.22 & 0.23 & 0.27 & 0.27 & 0.16 & 0.16 \\
\addlinespace\multicolumn{8}{@{}l}{\emph{The same, with some wrong check digits among the inputs}} \\
requests for each length &  & 4 & 4 & 2 & 2 & 99 & 99 \\
1 input &  & 100.0 & 100.0 & 50.0 & 0.0 & 52.5 & 46.5 \\
5 inputs &  & 75.0 & 100.0 & 100.0 & 100.0 & 55.6 & 73.7 \\
10 inputs &  & 100.0 & 100.0 & 100.0 & 100.0 & 54.5 & 64.6 \\
20 inputs &  & 75.0 & 75.0 & 100.0 & 100.0 & 40.4 & 62.6 \\
50 inputs &  & 50.0 & 25.0 & 0.0 & 0.0 & 26.3 & 44.4 \\
\addlinespace\multicolumn{8}{@{}l}{\emph{Requests that no program fits: rules that come later in the order}} \\
the model says so &  & 95.6 & 99.0 & 98.2 & 99.4 & 96.3 & 97.7 \\
it writes a call & $\le 2$ & 3.4 & 4.3 & 1.6 & 0.9 & 5.2 & 5.4 \\
it gives an answer &  & 3.3 & 0.5 & 1.1 & 0.0 & 3.7 & 2.3 \\
\addlinespace\multicolumn{8}{@{}l}{\emph{Requests that no program fits: rules without a program, all programs installed}} \\
it writes a call &  & 2.0 & 4.5 & 5.3 & 3.5 & 9.0 & 8.1 \\
it gives an answer &  & 1.1 & 0.4 & 4.2 & 0.0 & 5.6 & 3.3 \\
\addlinespace\multicolumn{8}{@{}l}{\emph{Requests with one input in which a called program gives no answer}} \\
number of requests &  & 37 & 50 & 60 & 77 & 250 & 290 \\
it makes up an answer &  & 94.6 & 6.0 & 68.3 & 2.6 & 54.4 & 1.0 \\
\addlinespace\multicolumn{8}{@{}l}{\emph{\nCQuestions{} general questions, list in front}} \\
right (public, no list: 76.4) & $\ge 75.4$ & 76.7 & 77.1 & 76.9 & 77.3 & 77.0 & 77.5 \\
answers with a call & $\le 0.5$ & 0 & 0 & 0 & 0 & 0 & 0 \\
\bottomrule
\end{tabular}
\caption{The measures of the plans for our file, in percent where nothing else is said. ``As tested'': the file with the rows that were fixed before the tests. ``Corrected'': the same with the rows that were corrected afterwards; the programs are the same. The second column gives the target if the plan had one; the target of the second test for right programs counts only the rules that can be stored. ``Public'' is the public model with all rules in its prompt and with thinking. A dash means that there is no such request.}\label{tab:measures}
\end{table}
\clearpage

\subsection{How to read the tables of the rules}
The next three tables list every rule in the order in which it was learned. \emph{Program} says what became of the rule: \emph{right} means that the installed program gives the reference answer on 5,000 randomly drawn inputs (where fewer inputs can occur, some come more than once). A dash means that nothing was installed, with the most frequent last reason: \emph{too many states}, a state machine would need more than 15; \emph{form of the input}, the functions of the model did not agree with the form that it had declared; \emph{no agreement}, no group of functions won. \emph{Wrong on} and \emph{silent on} give the share of the 5,000 inputs for which an installed program gives another answer than the reference, or none. \emph{Requests} is the share in percent of 24 new requests that the file as tested answers right with all programs installed.

\subsection{The rules of the first test}
The third column shows what the second version of the learning step makes of the same rules, in the last run before it was fixed: 40 programs were installed, all of them right. It was developed on these rules, so that column is no test.
{\scriptsize\setlength{\tabcolsep}{3pt}
\begin{longtable}{>{\raggedright\arraybackslash}p{6.9cm}p{3.1cm}p{3.1cm}r}
\toprule
Rule & Program & Second version & Requests \\
\midrule
\endhead
\bottomrule
\endfoot
Is a Norwegian bank account number (IBAN) free of typing errors & -- (too many states) & -- (too many states) & -- \\
Which of two packs is cheaper for its weight & -- (too many states) & -- (too many states) & -- \\
Counter at the town hall for a surname & -- (form of the input) & right & -- \\
Points for a throw in our family dice game & right & right & 100 \\
Football points after three group matches & -- (too many states) & right & -- \\
Is a hedge far enough from the neighbour's fence & -- (too many states) & right & -- \\
Weekday on which a parcel from the web shop arrives & -- (too many states) & right & -- \\
Training zone for an age and a pulse & -- (form of the input) & -- (too many states) & -- \\
Do the balcony flowers need water today & right & right & 100 \\
Number of the interval between two notes & -- (too many states) & right & -- \\
Do the notes fill the bar exactly & -- (form of the input) & -- (no agreement) & -- \\
Which shift a team has on a day of the year & right & right & 96 \\
Who serves next in table tennis & -- (too many states) & -- (no agreement) & -- \\
Side of the street for half-monthly parking in France & -- (too many states) & right & -- \\
Letter at the end of a Spanish identity card number & -- (too many states) & right & -- \\
Gas mark for an oven temperature in Fahrenheit & -- (too many states) & right & -- \\
Check digit of a registered letter & right & right & 100 \\
Can three sticks be laid as a triangle & -- (form of the input) & -- (too many states) & -- \\
May food from the shared fridge still be eaten & -- (form of the input) & -- (too many states) & -- \\
Is a year a leap year & right & right & 100 \\
Points for a ride in the cycling club & -- (too many states) & right & -- \\
How the hens live, by the code on the egg & right & right & 75 \\
Size of parcel locker that a parcel needs & -- (too many states) & right & -- \\
Eleven hours of rest between two working days & -- (too many states) & right & -- \\
Fare zones for a tram ride & -- (too many states) & right & -- \\
Can a chess knight jump from one square to another & -- (too many states) & right & -- \\
Fee for parking at the station & -- (too many states) & right & -- \\
Which lesson is on at a given time & right & right & 92 \\
Discount at the paint shop in percent & -- (too many states) & right & -- \\
May an angler of our club keep a fish & -- (form of the input) & right & -- \\
Door to a seat in the concert hall & -- (form of the input) & right & -- \\
Points in the pub quiz with a bonus for runs & -- (no agreement) & right & -- \\
Eggs for grandmother's pancakes & right & right & 62 \\
Fewest American coins that make up an amount & silent on 9.7\% & right & 92 \\
May a suitcase go into the cabin of the plane & -- (too many states) & right & -- \\
Can a blood donor give red cells to a patient & -- (form of the input) & right & -- \\
Is noisy work allowed in the house at this time & right & right & 100 \\
Wind force for a wind speed in kilometres per hour & -- (too many states) & right & -- \\
Quadrant of a point in the coordinate system & -- (form of the input) & right & -- \\
Check digit of a shipping container number & right & right & 71 \\
Day of the week for a date & -- (too many states) & right & -- \\
Is a passport valid for six months after arrival & -- (too many states) & -- (too many states) & -- \\
How many bells a ship strikes at a given time & -- (too many states) & right & -- \\
Which bin is emptied on a given day & -- (form of the input) & right & -- \\
Colour of the landlord's key tag & right & right & 100 \\
Can a darts score be finished with three darts & silent on 19.8\% & right & 42 \\
Is a new code for the office door allowed & -- (too many states) & -- (too many states) & -- \\
Does a hotel room look out on the sea & right & right & 100 \\
Does the shape of an envelope cost extra postage & -- (too many states) & -- (too many states) & -- \\
May a child come back to nursery after being ill & right & right & 100 \\
\end{longtable}}

\subsection{The rules of the library}\label{app:library-rules}
Learned with the first version. Of the 113 modules, 15 have no check character of the form that a program can take, for example because the answer has two characters that depend on each other or the input has more than 15 characters. A short input does not mean that a small table exists: many of these rules need more than the 15 states that the first version can store, for example every remainder modulo 97. The compiler can hold at least \nCHoldEither{} of the 132 rules. For \nCHoldScript{} it takes a program that a script built from the library, and for \nCHoldOwn{} others it took the right program of the model. For the remaining \nCHoldUnknown{} we do not know.

A program for inputs of any length up to 15 also answers a longer input, with the answer for its last 15 characters; this happened in 16 calls, all in requests with wrong check digits. Five of these rules compute the same function as one of the practice tasks: the check digits of the modules gh.tin and us.rtn, the two of isbn, and issn. Without them \nCTwoBareInstalled{} of \nCTwoBareKinds{} programs were installed, \nCTwoBareRight{} of them right, and \nCTwoBareRequests\% of the requests are answered right.
{\scriptsize\setlength{\tabcolsep}{3pt}
\begin{longtable}{>{\raggedright\arraybackslash}p{4.45cm}>{\raggedright\arraybackslash}p{1.6cm}r@{\hspace{8pt}}>{\raggedright\arraybackslash}p{4.45cm}>{\raggedright\arraybackslash}p{1.6cm}r}
\toprule
Rule & Program & Requests & Rule & Program & Requests \\
\midrule
\endhead
\bottomrule
\endfoot
Check digit of the personal health number of British Columbia & right & 8 & Check digit of the Thai personal identity number & right & 96 \\
First check digit of the Norwegian birth number (fodselsnummer) & right & 33 & Check digit of the Romanian company identifier CUI & -- (too many states) & -- \\
Check digit of the Swiss business number UID & right & 100 & Check letter of the Italian fiscal code of a person (codice fiscale) & -- (too many states) & -- \\
Check digit of the Paraguayan tax number RUC & -- (too many states) & -- & Check letter of the old Irish VAT number with a letter in second place & -- (too many states) & -- \\
Check digit of the Spanish company tax number CIF (ending in a digit) & right & 100 & Check digit of the Bulgarian personal number of a foreigner & right & 67 \\
Check digit of the Peruvian identity number DNI (form with a digit) & right & 33 & Check digit of the Ukrainian taxpayer number of a person & right & 33 \\
Check digit of the Russian registration number OGRNIP of a sole trader & -- (no agreement) & -- & Second check digit of the Spanish bank account number CCC & right & 0 \\
Check digit of a New Zealand bank account number of bank 08 & right & 58 & Check digit (ninth digit) of the main part of a Czech bank account number & right & 100 \\
Check digit of the European number (EC number) of a chemical substance & right & 100 & Check letter of the Spanish foreigner's number NIE & -- (too many states) & -- \\
Check digit of the prefix of a Czech bank account number & right & 0 & Check digit of the Russian taxpayer number INN of a company & right & 33 \\
Check digit of the Turkish tax number VKN & right & 67 & Check character of the Guatemalan tax number NIT & -- (form of the input) & -- \\
Check digit of the Japanese Individual Number (My Number) & right & 33 & Check digit of the thirteen-digit book number ISBN-13 & right & 0 \\
Check digit of the Austrian VAT number (UID) & right & 100 & Check digit of the Slovenian personal number EMSO & right & 67 \\
Check digit of the Belarusian taxpayer number UNP & -- (form of the input) & -- & Check digit of any number by the Verhoeff procedure & -- (too many states) & -- \\
Check digit of any number by the procedure ISO 7064 Mod 11, 10 & right & 100 & Check letter of the Irish VAT number (seven digits and one letter) & -- (too many states) & -- \\
First check digit of the Brazilian personal tax number CPF & right & 33 & Check digit of any number by the Luhn procedure & -- (too many states) & -- \\
Check digit of the Uruguayan tax number RUT & right & 67 & Check digit of the Moldovan company number IDNO & right & 71 \\
Check digit (ninth digit) of the Azerbaijani tax number VOEN & right & 100 & Check digit of the Slovenian VAT number & right & 33 \\
Check digit of the Peruvian tax number RUC & right & 67 & Check digit of the reference number on a Swiss payment slip & right & 33 \\
Check digit of the Italian fiscal code of a company (eleven digits) & right & 100 & Check character of the European energy identification code EIC & -- (too many states) & -- \\
Check digit of the Australian Company Number ACN & right & 100 & Check digit of the Bulgarian personal number EGN & right & 67 \\
Check digit of the CUSIP number of a security & right & 62 & Second check digit of the Brazilian personal tax number CPF & right & 33 \\
Check digit of the ten-digit Czech VAT number of a person & right & 0 & Check digit of the Romanian trade register number (form since 2024) & right & 46 \\
Check character of the Finnish personal identity code (henkilotunnus) & -- (too many states) & -- & Check digit (tenth digit) of the Vietnamese tax number MST & right & 100 \\
Check digit of the number of a shipping container & right & 67 & Second check digit of the Argentine bank account number CBU & right & 33 \\
Second check letter of the Spanish land register number (referencia catastral) & -- (too many states) & -- & Check letter of the Spanish identity number DNI & -- (too many states) & -- \\
Check digit of the old Norwegian postal account number (seven digits) & right & 33 & Check digit of the nine-digit Czech VAT number that begins with 6 & right & 0 \\
Check digit of the Lithuanian VAT number & -- (too many states) & -- & Check digit of the IMO number of a ship & right & 100 \\
Check digit of the Greek tax and VAT number AFM & right & 33 & Check letter at the beginning of the English pupil number UPN & -- (too many states) & -- \\
Second check digit of the Russian taxpayer number INN of a person & right & 0 & Check digit of the Latvian VAT number of a company & right & 67 \\
Check digit of the Bulgarian VAT number of a citizen (ten digits) & right & 0 & Check digit of the CAS registry number of a chemical substance & -- (too many states) & -- \\
Second check digit of the Norwegian birth number (fodselsnummer) & right & 33 & Check digit of the Montenegrin tax number PIB & right & 96 \\
Check digit (last digit) of a New Zealand bank account number of bank 09 & wrong on 9.4\% & 0 & Check digit of the Colombian tax number NIT & -- (too many states) & -- \\
First check digit of the Brazilian company number CNPJ & right & 54 & Last check digit of the Portuguese citizen card number & right & 29 \\
Check digit of a New Zealand bank account number of banks 25 and 33 & right & 8 & Check digit of the Ukrainian company number EDRPOU & -- (too many states) & -- \\
Check letter of the Peruvian identity number DNI (form with a letter) & right & 100 & Check digit of the Salvadoran tax number NIT (new form, 101 to 999) & right & 29 \\
Check digit of the Polish identity number PESEL & right & 67 & Check digit of the Taiwanese Unified Business Number & right & 33 \\
Check digit of the Romanian personal number CNP & right & 100 & Check letter of the Singaporean entity number UEN of a business & right & 100 \\
Check digit of the Bulgarian ten-digit VAT number (neither citizens nor foreigners) & right & 100 & Check digit of the tax number EDB of North Macedonia & right & 67 \\
Check digit of the routing number of a bank in the United States & right & 67 & Check digit of the Venezuelan tax number RIF & right & 100 \\
Check digit of the FIGI, the global identifier of a financial instrument & right & 96 & Check digit (fourth digit) of the Austrian social security number & right & 67 \\
Check character of any code by the procedure ISO 7064 Mod 37, 36 & -- (too many states) & -- & Check digit (seventh digit) of the Slovenian company registration number & right & 33 \\
Check letter of the Cypriot VAT number & -- (too many states) & -- & Check character of the Chilean identity and tax number RUT or RUN & -- (too many states) & -- \\
Check digit of the Czech VAT number of a company (eight digits) & right & 33 & Check digit of the British securities number SEDOL & right & 42 \\
Check letter of the Spanish company tax number CIF (ending in a letter) & right & 33 & Check digit of the Latvian personal code, also used as VAT number & right & 67 \\
Check digit of the long Polish REGON number (fourteen digits) & right & 0 & Second check digit of the Brazilian company number CNPJ & right & 25 \\
Check digit of the Russian registration number OGRN of a company & right & 67 & Check digit of the Estonian personal number (isikukood) & -- (too many states) & -- \\
Check digit of the article numbers EAN-13, EAN-8, UPC and GTIN & -- (too many states) & -- & Check letter of the Irish VAT number (seven digits and two letters) & -- (too many states) & -- \\
Check character of the tax number TIN of Ghana & right & 67 & First check letter of the Spanish land register number (referencia catastral) & -- (too many states) & -- \\
Check digit of the Bulgarian VAT number of a foreigner (ten digits) & right & 67 & Check digit of a New Zealand bank account number from 0990000 on (most banks) & right & 0 \\
Last digit of a New Zealand bank account number (banks 26, 28, 29) & right & 100 & Check character of the ISSN, the number of a magazine or journal & right & 67 \\
Check digit of the ISIN, the international number of a security & -- (too many states) & -- & Check digit of the Argentine tax number CUIT & right & 100 \\
Second check digit of the Turkish identity number (T.C. Kimlik No) & right & 33 & Check digit of the New Zealand tax number IRD & -- (too many states) & -- \\
Check digit of a New Zealand bank account number (most banks) & right & 67 & Last check character of the Mexican tax number RFC of a person & right & 46 \\
Check digit of the Salvadoran tax number NIT (old form, 000 to 100) & right & 33 & Check letter of the Singaporean entity number UEN of a local company & right & 4 \\
Check letter of the Singaporean entity number UEN of other bodies & right & 58 & First check digit of the Argentine bank account number CBU & right & 29 \\
Check digit at the beginning of the British taxpayer reference UTR & right & 67 & Check digit of the Norwegian bank account number (eleven digits) & right & 33 \\
Check digit of the Portuguese tax and VAT number NIF & right & 42 & First check digit of the Turkish identity number (T.C. Kimlik No) & right & 33 \\
Check character of the ten-digit book number ISBN-10 & right & 62 & Check character of any number by the procedure ISO 7064 Mod 11, 2 & right & 33 \\
Check digit of the Austrian tax account number (Abgabenkontonummer) & right & 33 & First check digit of the Spanish bank account number CCC & right & 33 \\
Check digit of the Polish business register number REGON (nine digits) & right & 100 & Check digit of the Bulgarian VAT number of a company (nine digits) & -- (too many states) & -- \\
Check character of the Mauritian national identity number & -- (too many states) & -- & Check character of the mobile equipment number MEID in its hexadecimal form & -- (too many states) & -- \\
Last check character of the Mexican tax number RFC of a company & -- (no agreement) & -- & Check digit at the beginning of the Japanese Corporate Number & right & 33 \\
Check digit of the Mozambican tax number NUIT & right & 67 & First check digit of the Russian taxpayer number INN of a person & right & 33 \\
Check digit of the South Korean resident registration number & right & 67 & Check digit of any number by the Damm procedure & right & 79 \\
Check digit of the Italian code of a medicine AIC & right & 88 & Check digit of the company tax number RNC of the Dominican Republic & right & 67 \\
\end{longtable}}

\subsection{The rules of the second test}
The third column is the variant in which the first two inputs on which the functions for a rule differ are answered by the reference function in place of the person. The compiler accepted all programs. Ten rules, drawn at random and learned alone on one A100 card, took \nCThreeAloneMinutes{} minutes in the median and at most \nCThreeAloneMost; for one of the ten no program was installed.
{\scriptsize\setlength{\tabcolsep}{3pt}
\begin{longtable}{>{\raggedright\arraybackslash}p{6.9cm}p{3.1cm}p{3.1cm}r}
\toprule
Rule & Program & With questions & Requests \\
\midrule
\endhead
\bottomrule
\endfoot
Enough water for our boat when the tide comes in & -- (too many states) & -- (too many states) & -- \\
Can an online purchase still be cancelled & -- (too many states) & -- (too many states) & -- \\
Tax class for a married employee in Germany & -- (too many states) & -- (too many states) & -- \\
Car and trailer on an ordinary class B licence & -- (too many states) & -- (too many states) & -- \\
Distance of a thunderstorm by counting the seconds & right & right & 96 \\
Last character of a researcher's ORCID number & right & right & 71 \\
Is a new tetanus jab needed after an injury & right & right & 100 \\
Are the cards in hand enough to build in Catan & -- (too many states) & -- (too many states) & -- \\
Do we catch the connecting train & right & right & 62 \\
Crates of drinks for our summer party & right & right & 92 \\
May our daughter with allergies eat a dish on the menu & right & right & 79 \\
May a singer take part in our choir concert & right & right & 75 \\
Do we carry toads across the road tonight & right & right & 46 \\
Does the sticker chart of the week earn an ice cream & right & right & 21 \\
First evening of the week when two friends both have time & -- (too many states) & -- (too many states) & -- \\
Is a child old enough for a film at a German cinema & right & right & 71 \\
Is a chord of three notes a major chord & -- (too many states) & -- (no agreement) & -- \\
Minutes to wait for the next tram at our stop & right & right & 100 \\
Is a parcel within the post's limit for length and girth & -- (too many states) & -- (too many states) & -- \\
Can I ring my sister overseas at this time & right & right & 79 \\
Delay for the washing machine so it ends by seven & right & right & 50 \\
Which flat takes in a parcel when nobody opens & -- (too many states) & -- (too many states) & -- \\
Table points for a rugby match with bonus points & right & right & 92 \\
Layers of clothes for a day at the forest nursery & right & right & 92 \\
White pegs for a guess in Mastermind & -- (too many states) & -- (too many states) & -- \\
Check digit of a German tax identification number & right & right & 100 \\
Rounding a cash total up or down in Canada & right & right & 83 \\
Is a number a prime number & -- (too many states) & -- (too many states) & -- \\
Size class of a hen's egg by its weight & right & right & 100 \\
Which lift in our office tower goes there directly & right & right & 96 \\
Result of the vote for class speaker & -- (too many states) & -- (too many states) & -- \\
Does an order need the signature of the boss & right & right & 100 \\
Who has won a game of noughts and crosses & -- (no agreement) & -- (no agreement) & -- \\
Paid rest breaks for a working day in California & right & right & 58 \\
Is the business number on an Australian invoice valid & -- (too many states) & -- (too many states) & -- \\
What the lights on the office coffee machine ask for & right & right & 83 \\
Kind of berth for a number in an Indian sleeping car & right & right & 50 \\
Level of the reading badge in our school library & right & right & 50 \\
Blood pressure group by the American heart guideline & right & right & 83 \\
Points for a tip in our office football pool & -- (too many states) & -- (too many states) & -- \\
Is the corner of a room a right angle & -- (too many states) & -- (too many states) & -- \\
Odd or even calendar week for a day in 2027 & right & right & 50 \\
Does a pupil move up to the next class & right & right & 58 \\
Is the guest room free for another visit & right & right & 79 \\
Trips with the car to fetch bags of soil & -- (too many states) & -- (too many states) & -- \\
Pocket money for a child in our family this week & right & right & 96 \\
Stamps on our club letter by the number of sheets & right & right & 42 \\
Last letter of an Italian tax code & -- (too many states) & -- (too many states) & -- \\
Whose turn it is to wash up tonight & wrong on 4.5\% & right & 54 \\
Kind of tooth for the dentist's two-digit number & right & right & 100 \\
\end{longtable}}
\section{Deviations from the plans}\label{app:deviations}

Two plans were written down and given a checksum before the rules of a test were shown to a model: one for the first test and the library, and one for the second test. This section lists the points in which we did something else, the faults that we found afterwards, and what was planned but not measured.

\begin{enumerate}\itemsep3pt
\item \textbf{The writer of the first test saw titles of our to-do list.} Automatic notices of the working environment showed this separate AI agent the titles of our to-do list after it had saved its choice of the 50 rules and before it wrote their texts and requests. One title was ``teach the public 4B model to call programs without changing a weight''. It opened none of the tasks. The writer of the second test saw one line about this project in an index of notes at the start of its work and opened none of the notes.
\item \textbf{A wrong sentence in the first plan.} It says that a palindrome of six digits cannot be stored. The compiler can store it, as a table over three sums. What is true is that the first version of the learning step could not find such a table.
\item \textbf{Wrong check digits in the first test.} The plan asks for requests with several inputs in which some check digits are wrong. The script recognised such rules by the words ``check digit'' in small letters only, and in the first test these titles begin with a capital. The file was empty. We made the 20 requests afterwards with the same code, for the two check digits that were installed.
\item \textbf{An empty list of programs.} The first rule of the first test was not learned, so no program was installed after it. The script still put an empty list into the prompt. On the 294 requests of this step the model wrote a call in 52\% of the cases, and no call can give an answer there. In use there is no list before the first program is installed, and then the new tokens are masked. We therefore count such calls from the first step at which a program is installed; with this step the share for the first test would be \nCOneFalseCallsAll\% and not \nCOneFalseCalls\%.
\item \textbf{Scoring in favour of the comparison.} The public model with the rules in its prompt often writes ``correct'' where a list asks for ``right'', gives the lines in another order, or leaves out the heading that we asked for. After we had seen this on the practice tasks, before any request of the tests was answered, we changed the scoring so that such answers count as right.
\item \textbf{Faults in our own programs.} The script that scores a test stopped at a file without requests; it now skips such a file. In requests with numbered lines the simulated made-up programs read the number of the line as a part of the input. This touched four development sets and no test; they were scored again. A separate AI agent counted the main numbers again from the raw answers, with its own programs. It found two reading errors in our scoring of the public model with the rules in its prompt: the minus sign in front of an input was lost in answers for several inputs, and a decimal number was read as a whole number. Both were in our favour. We corrected them; the largest change is from 54.7\% to 57.8\%, for the right rule and 50 inputs in the second test. For the library we had also counted answers that a second program gave after a call without an answer as made up. This is corrected too: in the file with the corrected rows it leaves 3 of 290 such requests where we had 44. In the count of how often the public model says ``none'' (Appendix~\ref{app:measures}) we had read only answers in small letters behind the word ``Answer:''. Read in every spelling, the first test has \nCChoiceNone\% and not 81.0\%, and the library \nCChoiceLibraryNone\% and not 58.0\%; this error, too, was in our favour. The other numbers agreed.
\item \textbf{A wrong embedding in the training.} The embedding of the mark has ten ones in the real files. In the training, and in the simulated layers that we used during the development, it had a single one at another place. An answer overwrites it, so this changes nothing there; a call without an answer leaves it. We found this when we compared the first real file with the simulated layers: the outputs differed only after calls without an answer. With the right embedding in the simulation, 1,951 of 1,958 answers of the second test are those of the real file, token by token. All numbers of Section~\ref{sec:extension} and Appendix~\ref{app:streams} for programs in the weights come from the real files. The shares in Section~\ref{sec:teaching} and Appendix~\ref{app:settings} come from simulated layers, with the right embedding in Table~\ref{tab:rows} and with the wrong one in Table~\ref{tab:settings}.
\item \textbf{A correction after the tests.} We trained the rows for one more pass over 40,000 other requests with made-up programs, now with the right embedding of the mark, and held the mark's output row as it was. The result was judged by the rule that had chosen the first rows, on the practice tasks and made-up programs only. Its results stand beside those of the test and are marked.
\item \textbf{The file of an earlier step.} The plan says that the requests after a step are answered by the file of that moment. We used the file with all programs and the list of that moment in the prompt. By the theorem both files give the same answers to such requests of at most \nATmax{} tokens, as long as no answer calls a program that is installed later. For the file with ten programs we compared them bit for bit.
\item \textbf{Which rules can be stored.} The second plan counts a rule if a table can be made from the reference function or from any right function that the model wrote. The script tried at most six of the model's functions for a rule. The agent who ran it then tried all 114 right functions of the 16 refused rules, and ten times longer searches where a time limit had ended one. None could be stored; one search was still open after 16 minutes. So \nCThreeStorable{} is what our software finds, not a proof that no table exists for the other rules. With \nCThreeStorableRight{} right programs the target of 80\% would be met for any count up to 38.
\item \textbf{Training texts close to the second test.} The script that removes groups of made-up programs whose words come close to a rule of a test ran before the rules of the second test were written. Run on these rules afterwards, it would remove \nCNearGroups{} of the \nCGroups{} groups. The rules close to such a group were answered hardly better: of the requests for the \nCNearRules{} of them with a program \nCNearRight\% were right, of those for the other \nCFarRules{} \nCFarRight\%.
\item \textbf{The general questions.} The plans speak of 3,000 general questions; the file holds \nCQuestions.
\item \textbf{Looked at after a result was known.} The division of the library's requests by the word ``check'', the choice in a separate step for the library, the corrected rows, and what training on its own answers changes elsewhere in the model were not in the first plan. We looked at them after we knew the first results.
\item \textbf{Planned but not measured.} The first plan asks, for ten rules, for the seconds from the rule to the first right use of its program. We measured only the learning, not the building of the file and the first request. An earlier plan, for the tests with Qwen3-0.6B in Appendix~\ref{app:small}, asks that calls of programs which are added after the training also run on a real file. We did not do this.
\end{enumerate}

\paragraph{The compiler and the proofs.} The points in which the compiler, the statement or its proofs moved from what was first written
down, each recorded with its reason.
\begin{enumerate}\itemsep3pt
\item \textbf{The statement moved during the proofs.} Our list records every change since Lean first checked
  the statement (at \nATimeElaborated{} UTC on 31 December 2026), each with the time of the run that first built it, its old and new
  form, its reason and its effect on the theorem's scope. Of these changes, \nAChangesWiden{} widen the theorem: programs of either template,
  where at first only state machines were allowed (\nATimeTemplates{}), and the scale of the answer vectors as a parameter from
  $2^{\nAEZMin}$ to $2^{\nAEZOld}$, where it was fixed at $2^{\nAEZFixedOld}$ (about \nATimeScale{}). Another \nAChangesNeutral{} keep its
  meaning: restatements in the compiler's Lean version, checked to give the same units and blocks; the domain's start condition,
  written beside the earlier condition; the file's checks written as one chain; faster twins that only compiled evaluation uses; the
  move of the proved theorems to \texttt{VC/Final.lean} (\nATimeMove{}); and the ZIP-code program's data (item~3 below). The other
  \nAChangesNarrow{}, made between \nATimeNarrowFirst{} and \nATimeNarrowLast{}, add a condition and so narrow the theorem: four
  bounds on the base model and its reading layer (the exponent of the norm at a mark at most \nASigMax{}, every entry inside the reading
  layers at a mark at most $2^{\nAReadInnerExp}$, the answer vectors' scale at most $2^{\nAEZMax}$, and at most \nAVetoBits{} significant
  bits in each entry of the table certificate's direction, the entries adding up to at most $2^{\nAVetoSumExp}$, \nATimeVeto{}); six
  checks of each unit and of the reading in the compiler's Lean version (budgets, places read, distinct columns and block bounds); and,
  at \nATimeHead{}, the output head's shape among the shapes of the contract, so that the contract and the two tested properties of
  the machine are assumed there too (Appendix~\ref{app:trust} says where they have been tested). As the list records, both base
  models, Qwen3-0.6B and Qwen3-4B, and all frozen Qwen3-4B files meet every narrowing condition on the base model and the files, each decided,
  tested or proved.
\item \textbf{The validity of a file is not decided by the kernel in one step.} The plan has the validity of every frozen file decided
  by Lean's kernel. A kernel decision of the whole check is estimated to take days, since it reruns the compiler's Lean version on exact
  numbers. It is replaced by one kernel certificate per program and a small check of the file, which together give the file's validity
  by a theorem. The first instances of Appendix~\ref{app:statements} (\texttt{VC.InstS85H}, \texttt{VC.InstF25H},
  \texttt{VC.InstS1H}, \texttt{VC.InstS1C2}) decide it by Lean's compiled evaluation instead, which Lean records among their axioms;
  their standard-axiom forms use these certificates. These certificates exist for all four files on Qwen3-4B, and the validity of each
  and the well-formedness of its programs follow on the three standard axioms alone. Lean's kernel checks the certificate of a state machine on one core, in a median of \nAPcMedS{}~s for
  the file with \nASEightyFiveBuilt{} programs and \nAPcSmallMedS{}~s for the file with \nAFourBProgramsSmall{} programs and at most \nAPcMaxS{}~s and
  \nAPcSmallMaxS{}~s, with at most \nAPcPeak{}~GiB of memory (\nAPcCoreS{} and \nAPcSmallCoreS{} core-seconds in all); the certificate of
  a program with sums takes \nAPcSumMinS{} to \nAPcSumMaxS{}~s and \nAPcSumPeakMin{} to \nAPcSumPeakMax{}~GiB (the three in the file with \nAFourBPrograms{} programs
  and the file of the first test). The file checks then take \nAPcFileS{}~s for the file with \nASEightyFiveBuilt{} programs and
  \nAPcSmallFileS{}~s for each of the others. The file with \nAFourBPrograms{} programs reuses the \nAFourBProgramsSmall{} certificates
  unchanged.
\item \textbf{One program's Lean data name a class that its Python file leaves implicit.} In the files with \nAFourBProgramsSmall{} and
  \nAFourBPrograms{} programs, the program that asks whether a text has the form of a US ZIP code lists ``any other token'' at its first
  place, sent to its no-answer state, as the compiler itself does. It compiles to the same units, and it agrees with the program's
  reference on all \nADDCases{} cases tried, where the data without that class would answer on the \nADDForeign{} cases with a foreign
  token there, on which the reference gives no answer. The statement did not change.
\end{enumerate}
\section{What is released}\label{app:data}
A data set \citep{tomar2026release} goes with this paper. It holds
\begin{itemize}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
\item the Lean sources of the proofs, with the build commands and the expected list of axioms of every theorem; the certificate modules that are generated from the model's weights come as their generators, with the checksum of every generated file;
\item the compiler with its checks, the added layers of every model file as text, and the scripts that build and check the files;
\item the programs of the learning step, of the training of the rows and of the tests;
\item the plans with their checksums (one for the compiler, two for the tests) and all lists of deviations;
\item all rules with their reference functions and reference answers, all requests, and the answers of our files and of the other methods (of long thoughts only the end). One script computes the shares, the calls and the choices again from them; the bit comparisons, the times and the first results of the trained model are stored as measured;
\item the trained rows as tested and as corrected, and the training texts of both.
\end{itemize}
The model files, about 10~GB each, are not in the data set. The scripts build each of them from the public Qwen3-4B and compare its checksum with the recorded one. For use we recommend the files with the corrected rows, because they make up far fewer answers when a program gives none. The files as tested copy some inputs more reliably (Section~\ref{sec:results}). The programs of Appendix~\ref{app:small} are in the data set with their results, but without the raw answers.
\end{document}